\documentclass[10pt]{amsart}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{mathtools,amssymb,lmodern,microtype}
\usepackage{enumitem,needspace,etoolbox}
\setlist[enumerate]{font=\normalfont}
\usepackage[a4paper,left=2.8cm,right=2.8cm,top=3cm,bottom=3cm]{geometry}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\AtBeginDocument{{\fontencoding{OT1}\footnotesize\selectfont}}
\hypersetup{pdftitle={Character heights and weight conjectures for saturated fusion systems}}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\AddToHook{cmd/subsubsection/before}{\Needspace{6\baselineskip}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4pc}{}{}
\makeatother
\numberwithin{equation}{section}
\allowdisplaybreaks
\renewcommand{\le}{\leqslant}
\renewcommand{\leq}{\leqslant}
\renewcommand{\ge}{\geqslant}
\renewcommand{\geq}{\geqslant}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Lin}{Lin}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\mh}{mh}
\DeclareMathOperator{\Syl}{Syl}
\newcommand{\F}{\mathcal{F}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\md}{\mathbf{m}}
\newcommand{\kk}{\mathbf{k}}
\newcommand{\ww}{\mathbf{w}}
\DeclareMathOperator{\Cl}{Cl}
\title[Heights and weight conjectures for fusion systems]{Character heights and weight conjectures for saturated fusion systems}
\date{}
\begin{document}
\begin{abstract}
In [R. Kessar, M. Linckelmann, J. Lynd and J. Semeraro, \textit{Weight conjectures for fusion
systems}, Adv. Math. \textbf{357} (2019), 106825], Conjectures 2.8, 2.9, 2.11 and 2.12 predict the
fusion system versions of Brauer's Height Zero Conjecture, the Eaton--Moret\'o conjecture, the
Kn\"orr--Robinson reformulation of Alperin's weight conjecture and Dade's ordinary conjecture,
respectively. Conjecture 2.3 predicts that the numbers of characters given by Alperin's weight
conjecture and by the ordinary weight conjecture agree for all saturated fusion systems. The purpose
of this preprint is to confirm these conjectures for all saturated fusion systems, where
Conjecture 2.3 is deduced from Alperin's weight conjecture for all blocks.
\end{abstract}
\maketitle

\section*{Comments from the submitter}
I am still trying to understand how Theorem~\ref{main} can be given a more elementary proof. The
present proof depends on the classification of finite simple groups (via \cite[Theorem~A]{NT} and the
list of almost simple groups with a strongly $p$-embedded subgroup in \cite[Proposition~2.5]{PS}). For
example, it does not use the conclusion of Brauer's Height Zero Conjecture, but it still depends on a
theorem of Navarro and Tiep \cite[Theorem~A]{NT}, which is itself one of the major steps in the proof
of the Height Zero Conjecture. Without their theorem, I currently know only longer candidate proofs,
which are still not elementary enough.

The deduction of \cite[Conjecture~2.3]{KLLS} uses Alperin's weight conjecture for all blocks, which
is Theorem~1.1 of OpenAI's preprint \cite{AWC}. There is also a formalisation of this result in
Lean~4 \cite{ZhB}.

It is also observed in Remark~\ref{rem:projective} that, for finite groups, the projective version
\cite[p.~2]{MaNa} of the Eaton--Moret\'o conjecture is equivalent to the original conjecture. To the
knowledge of the submitter, this equivalence has not been stated in the literature. By this
equivalence, a recent preprint \cite{Zh} on the Eaton--Moret\'o conjecture may also establish the projective version
for finite groups.

\section{Introduction}
Fix a prime $p$ and an algebraically closed field $k$ of characteristic~$p$. Let $B$ be a block
of a finite group with defect group $D$. Robinson's ordinary weight conjecture
\cite[Conjecture~4.1]{Rob96} predicts the number of ordinary irreducible characters in $B$ that
have a given defect and lie over a given linear character of a central $p$-subgroup. We consider
the case in which this subgroup is trivial. For blocks of positive defect, Robinson
\cite[pp.~765--766]{Rob04} reformulated the conjecture in terms of $B$-subpairs. The book of
Aschbacher, Kessar and Oliver \cite[Part~IV, Conjecture~5.49]{AKO} expresses the conjecture in terms
of the fusion system $\F$ and the family $\alpha$ of K\"ulshammer--Puig classes of $B$.

Kessar, Linckelmann, Lynd and Semeraro \cite[p.~6]{KLLS} define an integer $\md(\F,\alpha,d)$
for every saturated fusion system $\F$ on a finite $p$-group $D$, every $\F$-compatible family
$\alpha$ and every integer $d\geq0$. If $\F$ and $\alpha$ arise from the block $B$, then the
ordinary weight conjecture states that $\md(\F,\alpha,d)$ is the number of ordinary irreducible
characters of defect $d$ in $B$. The family $\alpha$ consists of classes $\alpha_Q\in
H^2(\Out_\F(Q),k^\times)$, one for each $\F$-centric subgroup $Q$ of $D$, that satisfy the
compatibility condition of \cite[Definition~4.1]{KLLS}. We recall the definition of
$\md(\F,\alpha,d)$ in Section~\ref{wt:section}. For notation and terminology on fusion systems we
follow \cite{AKO}.

Suppose that $|D|=p^n$. An ordinary irreducible character of defect $d$ in $B$ has height $n-d$.
By \cite[Remark~2.6]{KLLS}, $\md(\F,\alpha,n)>0$. If $D$ is abelian, then $\md(\F,\alpha,d)=0$
for $d\ne n$ by \cite[Proposition~2.7]{KLLS}. For nonabelian $D$ we determine the smallest
positive integer $j\le n$ with $\md(\F,\alpha,n-j)\ne0$. Following Eaton and Moret\'o
\cite[p.~5582]{EM}, we write $\mh(D)=m$ if $p^m$ is the smallest degree of a nonlinear
irreducible character of $D$.

\begin{theorem}\label{main}
Let $\F$ be a saturated fusion system on a nonabelian group $D$
of order~$p^n$, let $\alpha$ be an $\F$-compatible family and let
$m=\mh(D)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every integer $j$ with $0<j<m$, we have $\md(\F,\alpha,n-j)=0$.
\item We have $\md(\F,\alpha,n-m)>0$.
\end{enumerate}
\end{theorem}

For nonabelian $D$, Kessar, Linckelmann, Lynd and Semeraro \cite[Conjectures~2.8 and~2.9]{KLLS}
conjectured that $\md(\F,\alpha,d)\ne0$ for some $d\ne n$ and that $\mh(D)$ is the smallest
positive integer $j\le n$ with $\md(\F,\alpha,n-j)\ne0$. In \cite[Conjecture~2.9]{KLLS} the
integer $\mh(D)$ is described as the smallest positive integer $r$ such that $D$ has a character
of degree~$p^r$, where ``character'' means ``irreducible character''. These conjectures follow
from Theorem~\ref{main}. Both conjectures were known for every nonconstrained saturated fusion
system on an extraspecial group of order~$p^3$ and exponent~$p$, as noted in
\cite[Example~2.13]{KLLS} and proved in \cite[Proposition~5.6]{KLLS26}. By a theorem of Lynd and
Semeraro \cite[Theorem~1.1]{LySe}, every $\F$-compatible family is trivial if $\F$ is a
Benson--Solomon fusion system. Semeraro \cite{Sem} computed the integers $\md(\F,\alpha,d)$ for
these systems and used them to show that both conjectures hold. For odd $p$, Kessar, Semeraro,
Serwene and Tuvay \cite[Theorem~1.2]{KSST} proved both conjectures for the trivial family when
$D$ is a Sylow $p$-subgroup of $\mathsf{G}_2(p)$ and $O_p(\F)=1$. By Theorem~\ref{main}, if $D$
is nonabelian and $B$ satisfies the ordinary weight conjecture, then the smallest positive
height of an ordinary irreducible character in $B$ is $\mh(D)$, as conjectured by Eaton and
Moret\'o \cite[Conjecture~A]{EM}. Malle and Navarro \cite[p.~2]{MaNa} raised the question whether
the Eaton--Moret\'o conjecture has a projective version, that is, a version for the characters
that lie over a given linear character of a central $p$-subgroup. In Remark~\ref{rem:projective}
we note that, by a theorem of Murai \cite{Mu} and an argument of Sambale \cite{Sam}, such a version
follows from the original conjecture.

We prove Theorem~\ref{main} in Section~\ref{thm:section}. The integer $\md(\F,\alpha,n-m)$ is
defined as a sum over the $\F$-conjugacy classes of $\F$-centric subgroups $P$ of $D$. The
summand for $P$ is zero unless $P=D$ or $P$ is an $\F$-radical subgroup of index~$p^m$. For each
such proper subgroup $P$, the summand in \eqref{wt:formula} is the difference of two sums. The
second sum runs over orbits of linear characters of $P$ that induce irreducibly to $D$. A
character of $D$ can be induced in this way from several subgroups. For example, in the fusion
system $\F$ of $\mathrm{GL}_3(2)$ on a Sylow $2$-subgroup $D$, both elementary abelian subgroups
of order~$4$ are $\F$-centric-radical. The unique irreducible character of $D$ of
degree~$2$ is induced from a linear character of each.

We consider the graph whose vertices are the $\F$-centric-radical subgroups of $D$ of
index~$p^m$, where two distinct vertices are joined by an edge if some irreducible character of
$D$ is induced from a linear character of each. In Theorem~\ref{thm:components} we prove that
$\md(\F,\alpha,n-m)$ is at least the number of $\Out_\F(D)$-orbits on the connected components
of this graph. If the graph has no vertices, then only the summand for $D$ remains, and it is
positive. For every $\F$-centric-radical subgroup $P$ of index~$p^m$, distinct Sylow
$p$-subgroups of $\Out_\F(P)$ intersect trivially. Blau and Michler \cite{BM} proved Alperin's
weight conjecture \cite{Al} for groups with this property, see \cite[p.~623]{Ea}. An and Eaton
\cite[Corollary~1.5]{AE} proved this conjecture for blocks with trivial intersection defect
groups. The result of An and Eaton depends on the classification of finite simple groups. We need
only the special cases in Lemma~\ref{cnt:ti}, and we prove them without the classification. If $m=1$, then for each such $P$ the
Sylow $p$-subgroups of $\Out_\F(P)$ have order~$p$. In this case we apply the theorem of Navarro
and Tiep \cite[Theorem~A]{NT} on characters of relative $p'$-degree, which also depends on the
classification. For $m\geq2$ we use the classification in the proof of Lemma~\ref{exc:class}.

Let $z(A)$ be the number of isomorphism classes of projective
simple modules for a finite-dimensional $k$-algebra $A$.
For a saturated fusion system $\F$ on $D$ and an $\F$-compatible
family $\alpha$ we write, as in \cite[pp.~2--3]{KLLS},
\[
 \ww(\F,\alpha)=\sum_{Q\in\F^c/\F}z(k_{\alpha_Q}\Out_\F(Q)),\qquad
 \kk(\F,\alpha)=\sum_x\ww(C_\F(x),\alpha(x)).
\]
Here $\F^c/\F$ is a set of representatives of the $\F$-conjugacy
classes of $\F$-centric subgroups of $D$, and $k_{\alpha_Q}\Out_\F(Q)$ is
the twisted group algebra of $\Out_\F(Q)$ over $k$ with respect to
$\alpha_Q$. The integer $\ww(\F,\alpha)$ is the number of weights of
$(\F,\alpha)$. In the second sum, $x$ runs over a set of representatives of the
$\F$-conjugacy classes of elements of $D$, chosen such that $\langle x\rangle$ is
fully $\F$-centralised, and $\alpha(x)$ is the $C_\F(x)$-compatible family
induced by $\alpha$.

OpenAI's preprint \cite[Theorem~1.1]{AWC} states that every block has as many isomorphism
classes of simple modules as conjugacy classes of weights. By \cite[Proposition~4.5]{KLLS}, a
block with fusion system $\F$ and family $\alpha$ has $\ww(\F,\alpha)$ conjugacy classes of
weights. Assuming Alperin's weight conjecture for all blocks as stated in the preprint, we
obtain by \cite[Theorem~2.4]{KLLS} the equality $\sum_{d\ge0}\md(\F,\alpha,d)=\kk(\F,\alpha)$
proposed in \cite[Conjecture~2.3]{KLLS}. The proofs of Theorems~\ref{main} and~\ref{main:chains}
do not use Alperin's weight conjecture for all blocks.

Let $\sigma=(P_0<\cdots<P_t)$ be a chain of nontrivial subgroups of $D$ with $t\geq0$. We say
that $\sigma$ is \emph{normal} if each $P_i$ is normal in $P_t$, and we write $|\sigma|=t$ for
its length. Suppose that $\sigma$ is normal. An isomorphism in $\F$ from $\sigma$ to
$(R_0<\cdots<R_t)$ is an $\F$-isomorphism $\varphi\colon P_t\to R_t$ such that
$\varphi(P_i)=R_i$ for $0\le i\le t$. Write $N_D(\sigma)=\bigcap_{i=0}^t N_D(P_i)$. Following
Linckelmann \cite[Definition~5.1]{Lin}, we say that $\sigma$ is \emph{fully $\F$-normalised} if
$P_0$ is fully $\F$-normalised and either $t=0$ or $(P_1<\cdots<P_t)$ is fully
$N_\F(P_0)$-normalised. By \cite[p.~16]{KLLS}, each normal chain is isomorphic in $\F$ to a
fully $\F$-normalised chain.

For $\sigma$ fully $\F$-normalised, let $N_\F(\sigma)$ be the normaliser of $\sigma$ in $\F$ as
in \cite[Definition~5.2]{Lin}. By \cite[Proposition~5.3]{Lin} it is a saturated fusion system on
$N_D(\sigma)$. Denote by $\alpha(\sigma)$ the $N_\F(\sigma)$-compatible family induced by
$\alpha$ as in \cite[Proposition~4.6(3)]{KLLS}. Kessar, Linckelmann, Lynd and Semeraro
\cite[Conjectures~2.11 and~2.12]{KLLS} proposed the following analogues of the reformulation of
Alperin's weight conjecture by Kn\"orr and Robinson \cite[Theorem~4.6]{KR} and of Dade's
ordinary conjecture \cite[Conjecture~6.3]{Dade92}, respectively. We prove both in
Section~\ref{sec:chains} by pairing chains with the same stabiliser.

\begin{theorem}\label{main:chains}
Let $\F$ be a saturated fusion system on a nontrivial finite $p$-group $D$, let $\alpha$ be an
$\F$-compatible family and let $\mathcal{S}$ be a set of fully $\F$-normalised representatives
of the isomorphism classes in $\F$ of nonempty normal chains of nontrivial subgroups of $D$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have
\[
 \kk(\F,\alpha)=\sum_{\sigma\in\mathcal{S}}(-1)^{|\sigma|}
\kk(N_\F(\sigma),\alpha(\sigma)).
\]
\item For every nonnegative integer $d$, we have
\[
 \md(\F,\alpha,d)=\sum_{\sigma\in\mathcal{S}}(-1)^{|\sigma|}
                 \md(N_\F(\sigma),\alpha(\sigma),d).
\]
\end{enumerate}
\end{theorem}

\section{The integers \texorpdfstring{$\md(\F,\alpha,d)$}{m(F,alpha,d)}}\label{wt:section}

Let $\F$ be a saturated fusion system on a finite $p$-group $D$, and let
$\alpha$ be an $\F$-compatible family. Since $\F$ is saturated, the order of
$\Out_\F(D)$ is prime to $p$.

\subsection{Twisted group algebras}\label{wt:twisted}

In this subsection let $G$ be a finite group and let $\alpha\in H^2(G,k^\times)$. We write
$k_\alpha G$ for the twisted group algebra of $G$ over $k$ with respect to $\alpha$. If $J$ is a subgroup of $G$,
then $k_\alpha J$ is the twisted group algebra of $J$ over $k$ with respect to the restriction
of $\alpha$ to $J$, and we write ${}^gJ=gJg^{-1}$ for $g\in G$. For a finite-dimensional
$k$-algebra $A$ we denote by $\ell(A)$ the number of isomorphism classes of simple $A$-modules.
Recall that $z(A)$ is the number of isomorphism classes of projective simple $A$-modules.

The numbers $\ell(k_\alpha G)$ and $z(k_\alpha G)$ can be described in terms of a central
extension of $G$. As in the proof of \cite[Proposition~4.9(1)]{KLLS}, the class $\alpha$ is
represented by a $2$-cocycle with values in a finite subgroup $Z$ of $k^\times$, and the order
of $Z$ is prime to $p$. Let $\widehat{G}$ be the central extension of $G$ by $Z$ defined by such
a $2$-cocycle, and let $\lambda\colon Z\to k^\times$ be the inclusion. We say that
$(\widehat{G},\lambda)$ \emph{represents} $\alpha$. For $J\leq G$ let $\widehat{J}$ be the
inverse image of $J$ in $\widehat{G}$. By \cite[Proposition~4.9(1)]{KLLS} the $k_\alpha
J$-modules correspond to the $k\widehat{J}$-modules on which $Z$ acts by $\lambda$. We fix an
isomorphism from the group of all roots of unity in $\mathbb{C}$ of order prime to $p$ onto the
group of all roots of unity in $k$. Under this isomorphism $\lambda$ corresponds to a complex
linear character of $Z$, which we also denote by $\lambda$. For every $J\leq G$, the number
$z(k_\alpha J)$ is the number of complex irreducible characters of $\widehat{J}$ of $p$-defect
zero that lie over $\lambda$. If $J$ is a $p$-subgroup, then $\widehat{J}$ has a unique Sylow
$p$-subgroup, which is isomorphic to $J$, and $\widehat{J}$ is the direct product of $Z$ and
this subgroup.

We shall often use the equalities
\begin{equation}\label{wt:twist}
 z(k_\alpha G)=\ell(k_\alpha G)\quad\text{if }p\nmid|G|,\qquad
 z(k_\alpha G)=0\quad\text{if }O_p(G)\neq1 .
\end{equation}
The first equality holds because $k\widehat{G}$ is semisimple if $p$ does not
divide $|G|$, and the second equality holds by \cite[Lemma~4.11]{KLLS}. Let $O$ be the
Sylow $p$-subgroup of the inverse image of $O_p(G)$ in $\widehat{G}$. Since $O$ is a normal
$p$-subgroup of $\widehat{G}$, it acts trivially on every simple $k\widehat{G}$-module. If
$G=O_p(G)J$ and $O_p(G)\cap J=1$, then $\widehat{G}=O\widehat{J}$ and
$O\cap\widehat{J}=1$. We obtain
\begin{equation}\label{wt:inflate}
 \ell(k_\alpha G)=\ell(k_\alpha J)\quad
 \text{if }G=O_p(G)J\text{ and }O_p(G)\cap J=1 .
\end{equation}

Let $\Sigma$ be a finite $G$-set. We write $\Sigma/G$ for the set of $G$-orbits on $\Sigma$ and
$G_x$ for the stabiliser of $x\in\Sigma$ in $G$, and we define
\[
 \ell(G,\Sigma)=\sum_{x\in\Sigma/G}\ell(k_\alpha G_x),\qquad
 z(G,\Sigma)=\sum_{x\in\Sigma/G}z(k_\alpha G_x),
\]
where $x$ runs over a set of representatives of the $G$-orbits on $\Sigma$. Since $Z$ is central
in $\widehat{G}$, the sums do not depend on the choice of the representatives. If the class is not
clear from the context, then we write $\ell_\alpha(G,\Sigma)$ and $z_\alpha(G,\Sigma)$. If
$\Sigma$ is the disjoint union of $G$-invariant subsets $\Sigma_1$ and $\Sigma_2$, then
$\ell(G,\Sigma)=\ell(G,\Sigma_1)+\ell(G,\Sigma_2)$ and $z(G,\Sigma)=z(G,\Sigma_1)+z(G,\Sigma_2)$.
Let $\Sigma'$ be another finite $G$-set and let $\pi\colon\Sigma\to\Sigma'$ be a $G$-equivariant
map. Then
\begin{equation}\label{wt:fibres}
 \ell(G,\Sigma)=\sum_{y\in\Sigma'/G}\ell(G_y,\pi^{-1}(y)),\qquad
 z(G,\Sigma)=\sum_{y\in\Sigma'/G}z(G_y,\pi^{-1}(y)),
\end{equation}
since every nonempty intersection of a $G$-orbit on $\Sigma$ with $\pi^{-1}(y)$
is a $G_y$-orbit.

\subsection{The definition of \texorpdfstring{$\md(\F,\alpha,d)$}{m(F,alpha,d)}}

Recall that a subgroup $P$ of $D$ is \emph{$\F$-centric} if $C_D(R)=Z(R)$ for every
$\F$-conjugate $R$ of $P$, and \emph{$\F$-radical} if $O_p(\Out_\F(P))=1$. We say that
$P$ is \emph{$\F$-centric-radical} if it is $\F$-centric and $\F$-radical. By
\cite[Definition~4.1]{KLLS} the classes $\alpha_P\in H^2(\Out_\F(P),k^\times)$ of the $\F$-centric
subgroups $P$ of $D$ correspond to each other under the isomorphisms $\Out_\F(P)\to\Out_\F(R)$
that are induced by isomorphisms $P\to R$ in $\F$. If $P$ is $\F$-centric and
$G\leq\Out_\F(P)$, then we define $\ell(G,\Sigma)$ and $z(G,\Sigma)$ with respect to the
restriction of $\alpha_P$ to $G$. In particular, for subgroups of $\Out_\F(D)$ we use the
restrictions of $\alpha_D$. For a finite group $P$ let $\Irr(P)$ be the set of complex irreducible
characters of $P$. For an isomorphism $\varphi\colon P\to R$ of groups and
$\mu\in\Irr(P)$ we write $\varphi\mu=\mu\circ\varphi^{-1}$. Since inner automorphisms of $P$ fix
every character of $P$, this defines an action of $\Out_\F(P)$ on $\Irr(P)$.

Let $P$ be an $\F$-centric subgroup of $D$. As in \cite[p.~3]{KLLS} we denote by $\mathcal{N}_P$
the set of all normal chains
\[
 \sigma=(1=X_0<X_1<\cdots<X_s)
\]
of $p$-subgroups of $\Out_\F(P)$, where $s\geq0$ and every $X_i$ is normal in $X_s$. The length of
$\sigma$ is $|\sigma|=s$. The group $\Out_\F(P)$ acts on $\mathcal{N}_P$ by conjugation. For an
integer $d\geq0$ let $\Irr_d(P)$ be the set of all $\mu\in\Irr(P)$ such that $|P|/\mu(1)=p^d$. For
$\sigma\in\mathcal{N}_P$ and $\mu\in\Irr_d(P)$ let $I(\sigma)$ be the stabiliser of $\sigma$ in
$\Out_\F(P)$, and let $I(\sigma,\mu)$ be the stabiliser of $\mu$ in $I(\sigma)$. As in
\cite[p.~6]{KLLS} we define
\begin{equation}\label{wt:coefficient}
\begin{aligned}
 \ww_P(\F,\alpha,d)&=\sum_{\sigma\in\mathcal{N}_P/\Out_\F(P)}(-1)^{|\sigma|}
   \sum_{\mu\in\Irr_d(P)/I(\sigma)}z\bigl(k_{\alpha_P}I(\sigma,\mu)\bigr),\\
 \md(\F,\alpha,d)&=\sum_{P\in\F^c/\F}\ww_P(\F,\alpha,d).
\end{aligned}
\end{equation}
Here $\sigma$ runs over a set of representatives of the $\Out_\F(P)$-orbits on $\mathcal{N}_P$,
$\mu$ runs over a set of representatives of the $I(\sigma)$-orbits on $\Irr_d(P)$, and $P$ runs
over a set of representatives of the $\F$-conjugacy classes of $\F$-centric subgroups of $D$. The
inner sum is equal to $z(I(\sigma),\Irr_d(P))$.

If $P$ is not $\F$-radical, then $\ww_P(\F,\alpha,d)=0$ by \cite[Lemma~7.5]{KLLS}. The proof
uses \cite[Lemma~4.13]{KLLS}. Let $G$ be a finite group with $O_p(G)\neq1$, and let $f$ be an
integer-valued function on the set of subgroups of $G$ that is constant on conjugacy classes. By
this lemma we have
\[
 \sum_\sigma(-1)^{|\sigma|}f(N_G(\sigma))=0,
\]
where $\sigma$ runs over a set of representatives of the $G$-orbits on the set of normal chains
of $p$-subgroups of $G$ starting at~$1$, and $N_G(\sigma)$ is the stabiliser of $\sigma$ in $G$.
Indeed, this sum is equal to the corresponding sum over all chains of $p$-subgroups of $G$
starting at $1$ by \cite[Proposition~3.3]{KR}, in the form stated in \cite[Lemma~4.12]{KLLS}, and
the sum over all chains is $0$ by \cite[Lemma~2.1]{Th}. The involution in the proof of
\cite[Lemma~4.13]{KLLS} need not map normal chains to normal chains. For example, let $p=2$, let
$G$ be a dihedral group of order~$8$ and let $H$ be a subgroup of order~$2$ that is not normal in
$G$. Then this involution maps $(1<H)$ to $(1<H<G)$.

\subsection{Subgroups of small index}

In the rest of this section and in Sections~\ref{nb:section}
and~\ref{thm:section} we suppose that $D$ is nonabelian, and we write
\[
 n=\log_p|D|,\qquad m=\mh(D),\qquad q=p^m.
\]
Then $\Irr_{n-m}(D)$ is the set of all irreducible characters of $D$ of degree~$q$. If $R$ is a
normal subgroup of a finite group $P$, then we regard $\Irr(P/R)$ as the set of all characters
in $\Irr(P)$ whose kernel contains $R$. For $P\leq D$ let $\Lin(P)=\Irr(P/P')$ be the group of
linear characters of $P$. We write $\Lin(P)$ additively and set $(v+w)(x)=v(x)w(x)$ for
$v,w\in\Lin(P)$ and $x\in P$. If $P$ is $\F$-centric, then the action of $\Out_\F(P)$ on
$\Irr(P)$ makes $\Lin(P)$ a left module for $\Out_\F(P)$. Let $\mathcal{P}$ be the set of all
$\F$-centric-radical subgroups of $D$ of index~$q$.

\begin{lemma}\label{wt:small}
Let $P\neq D$ be an $\F$-centric-radical subgroup of $D$. Then
$|D:P|\geq q$. If $|D:P|=q$, then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The subgroup $P$ is normal in $D$ and contains $D'$.
\item The group $\Out_D(P)\cong D/P$ is an elementary abelian Sylow $p$-subgroup of
$\Out_\F(P)$, and distinct conjugates of $\Out_D(P)$ in $\Out_\F(P)$ intersect trivially.
\item The group $\Out_\F(P)$ acts faithfully on $\Lin(P)$, and
$C_{\Lin(P)}(\Out_D(P))=C_{\Lin(P)}(u)=\Irr(P/D')$ for every nonidentity element $u$ of
$\Out_D(P)$.
\item If $v\in\Lin(P)\setminus\Irr(P/D')$, then $\Ind_P^D(v)$ is irreducible.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that $1<|D:P|\leq q$. We adapt the proof of \cite[Lemma~6.2]{EM} and consider the
permutation character of $D$ on the cosets of $P$. It has degree at most~$q$ and contains the
trivial character, and every nonlinear irreducible character of $D$ has degree at least~$q$.
Therefore all irreducible constituents of the permutation character are linear, and $D'$ is
contained in its kernel. Since this kernel is contained in $P$, we obtain (i). In particular,
$P$ is fully $\F$-normalised. Since $\F$ is saturated and $C_D(P)\leq P$, the group
$\Out_D(P)\cong D/P$ is a Sylow $p$-subgroup of $\Out_\F(P)$. It is abelian because $D'\leq P$.

The automorphisms of $P$ that act trivially on $P/\Phi(P)$ form a $p$-group.
The group $\Irr(P/\Phi(P))$ is a subgroup of $\Lin(P)$. Thus the kernel of the action
of $\Out_\F(P)$ on $\Lin(P)$ is a normal $p$-subgroup of $\Out_\F(P)$, and it is trivial because
$P$ is $\F$-radical. This proves the first assertion of (iii).

Let $v\in\Lin(P)$. If the kernel of $v$ contains $D'$, then $v$ is $D$-invariant. Suppose
that it does not contain $D'$. Then $v$ does not extend to a linear character of $D$. By
Frobenius reciprocity every constituent of $\Ind_P^D(v)$ has degree at least~$q$.
As $|D:P|\leq q$, the character $\Ind_P^D(v)$ is irreducible of degree
$q=|D:P|$, and no nonidentity element of $\Out_D(P)$ fixes $v$. Such a character $v$
exists because $\Out_D(P)\neq1$ acts faithfully on $\Lin(P)$. Hence $|D:P|=q$. Moreover, a
character in $\Lin(P)$ is fixed by some nonidentity element of $\Out_D(P)$ if and only if its
kernel contains $D'$, and in this case it is $D$-invariant. This proves (iii) and (iv).

It remains to complete the proof of (ii). We write $U=\Out_D(P)$, $V=\Lin(P)$ and $W=\Irr(P/D')$.
By (iii) we have $W\neq V$. Thus the $p$-group $U$ fixes an element $x+W$ of order~$p$ in $V/W$.
Then $u\mapsto ux-x$ is a homomorphism from $U$ to $W$. It is injective since $C_V(u)=W$ for
$u\neq1$. As $px\in W$, we have $p(ux-x)=u(px)-px=0$. Therefore $U$ is elementary abelian.

Let $g\in\Out_\F(P)$, let $u$ be a nonidentity element of $U\cap{}^gU$, and let $H=\langle
U,{}^gU\rangle$. Since $U$ and ${}^gU$ are abelian, $H$ centralises $u$. By (iii) applied
to $U$ and to ${}^gU$, the group $H$ centralises $C_V(u)$. Let $h$ be a $p'$-element of
$H$. By Thompson's $A\times B$ lemma \cite[8.2.8]{KS} applied to $\langle h\rangle\times\langle
u\rangle$, the element $h$ acts trivially on $V$. As $H$ acts faithfully on $V$, we have $h=1$.
Therefore $H$ is a $p$-group, and $U={}^gU$ because $U$ and ${}^gU$ are Sylow
$p$-subgroups of $\Out_\F(P)$.
\end{proof}

\begin{lemma}\label{wt:restriction}
Let $P,R\in\mathcal{P}$, let $\Out_\F(D)_P$ be the stabiliser of $P$ in $\Out_\F(D)$, and let
$N=N_{\Out_\F(P)}(\Out_D(P))$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The groups $P$ and $R$ are $\F$-conjugate if and only if they lie in the
same $\Out_\F(D)$-orbit.
\item Restriction to $P$ induces an isomorphism $\Out_\F(D)_P\to N/\Out_D(P)$. The
restriction of $\alpha_P$ to $N$ is the inflation of the restriction of
$\alpha_D$ to $\Out_\F(D)_P$ along the homomorphism $N\to N/\Out_D(P)\cong\Out_\F(D)_P$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{wt:small} every subgroup in $\mathcal{P}$ is normal in $D$. In particular,
it is fully $\F$-normalised and fixed by $\operatorname{Inn}(D)$. An element of
$\Aut_\F(D)$ maps $P$ to an $\F$-conjugate of $P$. Conversely, suppose that $R$ is
$\F$-conjugate to $P$. By \cite[Part~I, Lemma~2.6(c)]{AKO} there is a morphism
$\varphi\colon N_D(P)\to D$ in $\F$ such that $\varphi(P)=R$. Since $N_D(P)=D$, we have
$\varphi\in\Aut_\F(D)$, which proves (i).

Let $A$ be the stabiliser of $P$ in $\Aut_\F(D)$. By \cite[Lemma~5.5(1),(2)]{KLLS} applied to
the chain $P<D$, restriction to $P$ induces a surjective homomorphism $\pi\colon A\to N$ whose
kernel is contained in $\operatorname{Inn}(D)$. As $\pi$ maps $\operatorname{Inn}(D)$ onto
$\Out_D(P)$, it induces an isomorphism from $\Out_\F(D)_P=A/\operatorname{Inn}(D)$ to
$N/\Out_D(P)$. By \cite[Lemma~4.2(2)]{KLLS} applied to $P\lhd D$, the images of $\alpha_P$ and
$\alpha_D$ in $H^2(A,k^\times)$ are equal. Hence the two classes in the second assertion of (ii)
have the same image under the inflation map $H^2(N,k^\times)\to H^2(A,k^\times)$ along $\pi$.
Since the kernel of $\pi$ is a $p$-group, every homomorphism from this kernel to $k^\times$ is
trivial. By the inflation-restriction exact sequence the inflation map is injective. Therefore
the two classes are equal.
\end{proof}

\subsection{The formula for \texorpdfstring{$\md(\F,\alpha,n-m)$}{m(F,alpha,n-m)}}

\begin{theorem}\label{wt:boundary}
Suppose that $D$ is nonabelian. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every integer $j$ with $0<j<m$, we have $\md(\F,\alpha,n-j)=0$.
\item We have
\begin{equation}\label{wt:formula}
\begin{aligned}
 &\md(\F,\alpha,n-m)=\ell\bigl(\Out_\F(D),\Irr_{n-m}(D)\bigr)\\
 &\quad+\sum_{P\in\mathcal{P}/\Out_\F(D)}\Bigl(z\bigl(\Out_\F(P),\Lin(P)\bigr)
  -\ell\bigl(N_{\Out_\F(P)}(\Out_D(P)),\Lin(P)\setminus\Irr(P/D')\bigr)\Bigr).
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Let $j$ be an integer with $0<j\leq m$. Suppose that $P$ is an $\F$-centric-radical
subgroup of $D$ with $\ww_P(\F,\alpha,n-j)\neq0$. Then there is $\mu\in\Irr(P)$ such that
$|D:P|\,\mu(1)=p^j$. Suppose first that $P=D$. Then $\mu$ is an irreducible character of $D$ of
degree~$p^j$. Therefore $j=m$. As $\Out_\F(D)$ is a $p'$-group, the only chain in
$\mathcal{N}_D$ is the trivial chain $(1)$. By \eqref{wt:twist} the summand for $P=D$ is therefore
$\ell(\Out_\F(D),\Irr_{n-m}(D))$. Suppose now that $P\neq D$. By Lemma~\ref{wt:small} we have
$q\leq|D:P|\leq p^j$. Hence $j=m$, $P\in\mathcal{P}$ and $\Irr_{n-m}(P)=\Lin(P)$. We have $j=m$
in both cases, which proves (i). By Lemma~\ref{wt:restriction}(i) it remains to compute
$\ww_P(\F,\alpha,n-m)$ for $P\in\mathcal{P}$. For $m=1$ and the trivial family, the contribution
of the chains of positive length was computed in \cite[Lemma~2.1]{KSST}.

Let $X=\Out_\F(P)$, $U=\Out_D(P)$, $N=N_X(U)$, $V=\Lin(P)$ and $W=\Irr(P/D')$. By
Lemma~\ref{wt:small} every nontrivial $p$-subgroup of $X$ lies in exactly one Sylow $p$-subgroup
of $X$. Thus every chain in $\mathcal{N}_P$ of positive length is conjugate in $X$ to a chain
$\sigma$ of subgroups of $U$. If $g\in X$ maps $\sigma$ to a chain of subgroups of $U$, then
$g\in N$. In particular, $I(\sigma)\leq N$. As $U$ is the only Sylow $p$-subgroup of $N$, the
contributions of the chains of positive length to $\ww_P(\F,\alpha,n-m)$ and to the
corresponding alternating sum for $N$ are equal. The chain $(1)$ contributes $z(X,V)$ and
$z(N,V)$, respectively. Since $U$ is a nontrivial normal $p$-subgroup of $N$, the alternating
sum for $N$ is $0$ by \cite[Lemma~4.13]{KLLS}. We obtain
\[
 \ww_P(\F,\alpha,n-m)=z(X,V)-z(N,V).
\]
For $v\in V$ the group $U\cap N_v$ is the only Sylow $p$-subgroup of $N_v$. By
Lemma~\ref{wt:small}(iii) it is equal to $U$ if $v\in W$, and it is trivial if
$v\in V\setminus W$. Therefore $z(N,V)=\ell(N,V\setminus W)$ by \eqref{wt:twist}, which
completes the proof.
\end{proof}

In the next lemma we express the last term in \eqref{wt:formula}
in terms of characters of $D$. The proof is similar to that of \cite[Lemma~2.4]{KSST} for a
characteristic subgroup of index~$p$ and the trivial family.

\begin{lemma}\label{wt:pairs}
Let $P\in\mathcal{P}$, let $N=N_{\Out_\F(P)}(\Out_D(P))$, and let $E$ be an $N$-invariant subset
of $\Lin(P)\setminus\Irr(P/D')$. Then
\[
 \ell(N,E)=\ell\bigl(\Out_\F(D)_P,\{\Ind_P^D(v):v\in E\}\bigr).
\]
\end{lemma}

\begin{proof}
Let $\mathcal{X}=\{\Ind_P^D(v):v\in E\}$ and $U=\Out_D(P)$. For $v\in E$ the irreducible
constituents of the restriction of $\Ind_P^D(v)$ to $P$ are the characters in the $U$-orbit of
$v$. Induction therefore defines a bijection from the set of $U$-orbits on $E$ to $\mathcal{X}$.
It is equivariant with respect to the actions of $N/U$ and $\Out_\F(D)_P$ and the isomorphism
between these groups in Lemma~\ref{wt:restriction}(ii). Let $v\in E$ and $\chi=\Ind_P^D(v)$. The
stabiliser in $N$ of the $U$-orbit of $v$ is $UN_v$, and $U\cap N_v=1$ by
Lemma~\ref{wt:small}(iii). So the homomorphism $N\to\Out_\F(D)_P$ maps $N_v$ isomorphically onto
the stabiliser of $\chi$ in $\Out_\F(D)_P$. By Lemma~\ref{wt:restriction}(ii) the restrictions of
$\alpha_P$ and $\alpha_D$ to these stabilisers correspond to each other under this isomorphism.
This proves the lemma.
\end{proof}

\section{Simple modules of twisted group algebras}

We use the notation of Section~\ref{wt:twisted}. Let $G$ be a finite group. First, let $K$ be a
normal $p'$-subgroup of $G$ and let $\Sigma$ be a finite $G$-set on which $K$ acts trivially. By
Clifford theory we express the numbers $\ell(G,\Sigma)$ and $z(G,\Sigma)$ in terms of subgroups
of $G/K$. Then we show that certain twisted group algebras have projective simple modules.
Finally, we suppose that distinct Sylow $p$-subgroups of $G$ intersect trivially, and we compare
the numbers for $G$ with those for the normaliser of a Sylow $p$-subgroup.

\subsection{Clifford theory}

\begin{lemma}\label{lem:clifford}
Let $K$ be a normal $p'$-subgroup of a finite group $G$, let $\alpha\in H^2(G,k^\times)$, and
let $\Theta$ be the set of isomorphism classes of simple $k_\alpha K$-modules, on which $G$ acts
via conjugation in $k_\alpha G$. Then there are classes $\beta_\theta\in
H^2(G_\theta/K,k^\times)$, one for each $\theta\in\Theta$, such that for every subgroup $J$ of
$G$ with $K\leq J$ and every finite $J$-set $\Sigma$ on which $K$ acts trivially we have
\[
 \ell(J,\Sigma)=\sum_{\theta\in\Theta/J}\ell_{\beta_\theta}(J_\theta/K,\Sigma),
 \qquad
 z(J,\Sigma)=\sum_{\theta\in\Theta/J}z_{\beta_\theta}(J_\theta/K,\Sigma).
\]
\end{lemma}

\begin{proof}
We adapt the argument of the Fong--Reynolds reduction to twisted group algebras. The algebra
$k_\alpha G$ has a basis $\{u_x:x\in G\}$ such that $u_xu_y\in k^\times u_{xy}$ for all $x,y\in
G$. Conjugation by $u_x$ leaves $k_\alpha K$ invariant and defines the action of $x$ on $\Theta$.
Since $K$ is a $p'$-group, the subalgebra $k_\alpha K$ is semisimple. For $\theta\in\Theta$
let $e$ be the corresponding primitive central idempotent of $k_\alpha K$. Then $B=e\,k_\alpha
K$ is a full matrix algebra over $k$, and by the Skolem--Noether theorem every automorphism of
the $k$-algebra $B$ is inner. Let $x\in G_\theta$. Then conjugation by $u_x$ induces an
automorphism of $B$. Hence $Bu_x$ contains an element $c_x$ that is invertible in $e\,k_\alpha
G\,e$ and centralises $B$. This element is unique up to a scalar in $k^\times$, and $Bu_x=Bc_x$
depends only on the coset $xK$. We may therefore choose the elements $c_x$ such that $c_x=c_y$
whenever $xK=yK$. For all $x,y\in G_\theta$ there is $\beta(x,y)\in k^\times$ such that
$c_xc_y=\beta(x,y)c_{xy}$. The map $\beta$ induces a $2$-cocycle on $G_\theta/K$, and we denote
the class of this $2$-cocycle by $\beta_\theta$.

Let $K\leq J\leq G$. Since the different $G$-conjugates of $e$ are pairwise orthogonal, we have
\[
 e\,k_\alpha J\,e=\bigoplus_{xK\in J_\theta/K}Bc_x
 \cong B\otimes_k k_{\beta_\theta}(J_\theta/K).
\]
Let $f$ be the sum of the different $J$-conjugates of $e$. It is a central idempotent of
$k_\alpha J$, and the ideal of $f\,k_\alpha J$ that is generated by $e$ is $f\,k_\alpha J$. Thus
the algebras $f\,k_\alpha J$, $e\,k_\alpha J\,e$ and $k_{\beta_\theta}(J_\theta/K)$ are Morita
equivalent. A Morita equivalence preserves simple modules and projective modules. If $\theta$
runs over a set of representatives of the $J$-orbits on $\Theta$, then the sum of the
corresponding idempotents $f$ is $1$. This proves the claim if $|\Sigma|=1$.

For $g\in G$ conjugation by $u_g$ maps $e$ to the idempotent corresponding to $g\theta$, and it
maps $c_x$ to a scalar multiple of the element chosen for $gxg^{-1}$ and $g\theta$. Therefore
$\beta_\theta$ and $\beta_{g\theta}$ correspond to each other under the isomorphism
$G_\theta/K\to G_{g\theta}/K$ induced by $g$. Now let $\Sigma$ be arbitrary. Since $K$ acts
trivially on $\Sigma$, the stabiliser $J_y$ of every $y\in\Sigma$ contains $K$, and we can apply
the case $|\Sigma|=1$ with $J_y$ in place of $J$. Hence both sides of the first equality are equal
to the sum of the numbers $\ell(k_{\beta_\theta}((J_y\cap J_\theta)/K))$, where $(y,\theta)$ runs
over a set of representatives of the $J$-orbits on $\Sigma\times\Theta$. If we replace $\ell$ by
$z$, we obtain the second equality.
\end{proof}

\subsection{Projective simple modules}

\begin{lemma}\label{lem:projective}
Let $L$ be a normal subgroup of a finite group $G$ such that $|G:L|$ is prime
to $p$, let $\alpha\in H^2(G,k^\times)$, and let $q>1$ be a power of $p$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that $L\cong\mathrm{SL}_2(q)$, or that $p=3$ and $L\cong M_{11}$,
or that $p=5$ and $L\cong{}^2\mathsf{F}_4(2)'$. Then $\alpha$ is the inflation of a class
in $H^2(G/L,k^\times)$, and $z(k_\alpha G)>0$.
\item Suppose that $L$ and $p$ are as in \textup{(i)}, or that $L\cong\mathrm{PSL}_2(q)$. If
$\alpha$ is the inflation of $\beta\in H^2(G/L,k^\times)$, then $z(k_\alpha
G)\geq\ell(k_\beta(G/L))$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (i) the Schur multiplier of $L$ is a $p$-group. For $M_{11}$ and ${}^2\mathsf{F}_4(2)'$ it is
trivial by \cite[pp.~18 and~74]{Atlas}. If $L\cong\mathrm{SL}_2(q)$, then for every prime $r\neq
p$ the Sylow $r$-subgroups of $L$ are cyclic or generalised quaternion by \cite[Chapter~II,
Theorem~8.10(a)]{Hu}, and the claim follows from \cite[Chapter~V, Theorems~25.1
and~25.3(a)]{Hu}. Since $k^\times$ is divisible and contains no element of order~$p$, we obtain
$H^2(L,k^\times)=0$. Moreover, $H^1(L,k^\times)=0$ because $L$ is generated by $p$-elements. By
the Lyndon--Hochschild--Serre spectral sequence the inflation map
$H^2(G/L,k^\times)\to H^2(G,k^\times)$ is therefore an isomorphism.

To prove (ii), we first show that $G$ has a complex character $\chi$ whose restriction to $L$ is
irreducible and has $p$-defect zero. Suppose that $L$ is isomorphic to $\mathrm{SL}_2(q)$ or
$\mathrm{PSL}_2(q)$. The group $G$ acts by conjugation on the set $\Syl_p(L)$, which has $q+1$
elements. As each $U\in\Syl_p(L)$ acts regularly on $\Syl_p(L)\setminus\{U\}$, the action of $L$
on $\Syl_p(L)$ is $2$-transitive. So the permutation character of $G$ on $\Syl_p(L)$ is the sum
of the trivial character and a character $\chi$ of degree $q=|L|_p$ whose restriction to $L$ is
irreducible. This restriction is the Steinberg character of $L$. Suppose now that $L$ is
isomorphic to $M_{11}$ or ${}^2\mathsf{F}_4(2)'$. Then $|L|_p=p^2$, and by \cite[pp.~18
and~74--75]{Atlas} the group $L$ has an irreducible character of degree~$45$ or $300$,
respectively, that extends to $\operatorname{Aut}(L)$. This degree is divisible by $p^2$. We
obtain $\chi$ by composing an extension with the homomorphism $G\to\operatorname{Aut}(L)$ given
by conjugation.

Let $(H,\lambda)$ represent $\beta$, and let $\widehat{G}$ be the group of all pairs $(g,h)\in
G\times H$ such that $h$ maps to $gL$ in $G/L$. Let $\gamma$ be a $2$-cocycle that defines
the central extension $H$ of $G/L$. Then the inflation of $\gamma$ to $G$ defines the central
extension $\widehat{G}$ of $G$. Hence $(\widehat{G},\lambda)$ represents $\alpha$. The projection
$\widehat{G}\to H$ is surjective with kernel $L\times\{1\}$. We regard $\chi$ and the
irreducible characters $\psi$ of $H$ that lie over $\lambda$ as characters of $\widehat{G}$. By
Gallagher's theorem the products $\chi\psi$ are irreducible and distinct. They lie over
$\lambda$, and they have $p$-defect zero because $\chi(1)$ is divisible by
$|L|_p=|\widehat{G}|_p$. As $H$ is a $p'$-group, there are exactly $\ell(k_\beta(G/L))$ such
characters $\psi$. This proves (ii). As $\ell(k_\beta(G/L))>0$, we also have $z(k_\alpha G)>0$
in (i).
\end{proof}

\begin{lemma}\label{lem:prime}
Let $G$ be a finite group acting by automorphisms on a finite abelian
$p$-group $V$ and let $U\in\Syl_p(G)$. Suppose that $|U|=p$ and that $U$ acts
nontrivially on $V$. Then for every $\alpha\in H^2(G,k^\times)$
there exists $v\in V$ such that $z(k_\alpha G_v)>0$.
\end{lemma}

\begin{proof}
Let $(\widehat{G},\lambda)$ represent $\alpha$ as in Section~\ref{wt:twisted}, and let $Z$ be
the kernel of $\widehat{G}\to G$. We write $A=\Irr(V)$ and $T=A\rtimes\widehat{G}$, where
$\widehat{G}$ acts on $A$ via the homomorphism $\widehat{G}\to G$. Then $Z\leq Z(T)$. The Sylow
$p$-subgroup $A\rtimes U$ of $T/Z$ is nonabelian, since $U$ acts nontrivially on $V$ and hence
on $A$. As $\lambda(1)=1$, by the theorem of Navarro and Tiep \cite[Theorem~A]{NT} there is
$\chi\in\Irr(T)$ lying over $\lambda$ such that $p\mid\chi(1)$.

Let $\mu$ be an irreducible constituent of the restriction of $\chi$ to $A$. Then there is $v\in
V$ such that $\mu(a)=a(v)$ for all $a\in A$. The inertia group of $\mu$ in $T$ is
$A\rtimes\widehat{G_v}$, and $\mu$ has an extension to this group whose kernel contains
$\widehat{G_v}$. By the Clifford correspondence and Gallagher's theorem we have
$\chi(1)=|G:G_v|\psi(1)$ for some $\psi\in\Irr(\widehat{G_v})$ lying over $\lambda$. If $p\mid|G:G_v|$,
then $p\nmid|G_v|$ and $z(k_\alpha G_v)=\ell(k_\alpha G_v)>0$ by \eqref{wt:twist}. Otherwise
$p\mid\psi(1)$ and $|\widehat{G_v}|_p=p$. Thus $\psi$ has $p$-defect zero and $z(k_\alpha
G_v)>0$.
\end{proof}

\subsection{Groups with trivial intersection Sylow \texorpdfstring{$p$}{p}-subgroups}

In this subsection $G$ is a finite group with a nontrivial Sylow $p$-subgroup $U$, and we
suppose that distinct conjugates of $U$ in $G$ intersect trivially. Let $\alpha\in
H^2(G,k^\times)$. Let $H$ be a subgroup of $G$ whose order is divisible by $p$. Then the Sylow
$p$-subgroups of $H$ are the nontrivial subgroups of the form $H\cap{}^gU$ with $g\in G$.
Hence distinct Sylow $p$-subgroups of $H$ intersect trivially. The proof of the following lemma
is similar to that of \cite[Lemma~2.2]{Ea}.

\begin{lemma}\label{cnt:coprime}
Let $G$ be a finite group with an abelian Sylow $p$-subgroup $U$ that is not cyclic. Suppose that
distinct conjugates of $U$ in $G$ intersect trivially. Then $U$ centralises every normal
$p'$-subgroup of $G$.
\end{lemma}

\begin{proof}
Let $K$ be a normal $p'$-subgroup of $G$. If $1\neq u\in U$, then $C_K(u)$ normalises $U$, since
$U$ is the only Sylow $p$-subgroup of $G$ that contains $u$. So $[C_K(u),U]\leq K\cap U=1$. As
$U$ is abelian and not cyclic, $K$ is generated by the groups $C_K(u)$ with $1\neq u\in U$ by
\cite[8.3.4(b)]{KS}. Therefore $U$ centralises $K$.
\end{proof}

\begin{lemma}\label{cnt:ti}
Let $G$ be a finite group with a nontrivial Sylow $p$-subgroup $U$, let $N=N_G(U)$ and let
$\alpha\in H^2(G,k^\times)$. Suppose that distinct conjugates of $U$ in $G$ intersect trivially
and that one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The group $U$ is normal in $G$.
\item We have $|U|=p$.
\item The group $G$ has a normal subgroup that is isomorphic to $\mathrm{SL}_2(|U|)$.
\end{enumerate}
Then $\ell(k_\alpha G)=z(k_\alpha G)+\ell(k_\alpha N)$.
\end{lemma}

\begin{proof}
If (a) holds, then $N=G$, and the claim follows from \eqref{wt:twist}.
Suppose that (b) holds. Let $(\widehat{G},\lambda)$ represent $\alpha$, let $Z$ be the kernel of
$\widehat{G}\to G$, and let $U_1$ be the Sylow $p$-subgroup of $\widehat{U}$. It is a Sylow
$p$-subgroup of $\widehat{G}$ of order~$p$ with normaliser $\widehat{N}$. Let $e$ be the
primitive idempotent of $kZ$ corresponding to $\lambda$. The simple modules in the blocks of
$k\widehat{G}e$ are the simple $k\widehat{G}$-modules on which $Z$ acts by $\lambda$. Up to
isomorphism, a block of defect zero contains exactly one simple module, which is projective, and
a block of positive defect contains no projective simple module. The blocks of $k\widehat{G}e$
of defect zero therefore contribute $z(k_\alpha G)$ to $\ell(k_\alpha G)$. Let $B$ be a block of
$k\widehat{G}e$ with defect group $U_1$, and let $b$ be its Brauer correspondent in
$\widehat{N}$. We show that $B$ and $b$ contain the same number of simple modules. For $p=2$
both numbers are $1$ by \cite[Theorem~11.3]{Nav}. Suppose that $p$ is odd. By
\cite[Theorem~9.7]{Nav} there is a block $c$ of $C_{\widehat{G}}(U_1)$ such that $B$ and $b$ are
the induced blocks $c^{\widehat{G}}$ and $c^{\widehat{N}}$, respectively. By
\cite[Theorem~11.13(c) and p.~261]{Nav} both numbers are equal to the index of
$C_{\widehat{G}}(U_1)$ in the stabiliser of $c$ in $\widehat{N}$. The block idempotents of $B$
and $b$ have the same nonzero image under the Brauer homomorphism with respect to $U_1$, which
fixes $e$. Therefore $b$ is a block of $k\widehat{N}e$. Every defect group of a block of
$\widehat{N}$ contains the normal subgroup $U_1$. By Brauer's first main theorem
\cite[Theorem~4.17]{Nav} the blocks $b$ are all the blocks of $k\widehat{N}e$. Summing over the
blocks $B$ of $k\widehat{G}e$ with defect group $U_1$, we obtain $\ell(k_\alpha G)-z(k_\alpha
G)=\ell(k_\alpha N)$.

Suppose that (c) holds. Let $r=|U|$, and let $L\cong\mathrm{SL}_2(r)$ be a normal subgroup of
$G$. Since $|L|_p=r=|G|_p$, we have $U\leq L$, and $|G:L|$ is prime to $p$. We may suppose that
$L=\mathrm{SL}_2(r)$ and that $U$ is the group of upper unitriangular matrices. We regard
$\mathbb{F}_r$ as a subfield of $k$. By \cite[Theorems~2.7 and~2.11 and Section~2.8]{Hum} there
are simple $kL$-modules $S_0,\dots,S_{r-1}$ that represent the isomorphism classes of simple
$kL$-modules and have the following properties. The space $C_{S_j}(U)$ has dimension~$1$, and
$\operatorname{diag}(t,t^{-1})$ acts on it as multiplication by $t^j$ for every
$t\in\mathbb{F}_r^\times$. If $j=\sum_ij_ip^i$ with $0\leq j_i<p$, then the dimension of $S_j$ is
$\prod_i(j_i+1)$. For $j<r-1$ this number is smaller than $r$. As the dimension of every projective
$kL$-module is divisible by $r$, the module $S_j$ is not projective for $j<r-1$. The Steinberg
character of $L$ has degree~$r$ and $p$-defect zero. Hence there is a projective simple
$kL$-module of dimension~$r$, and it is isomorphic to $S_{r-1}$. The group $N_L(U)$ is the
semidirect product of $U$ and the cyclic group of all matrices $\operatorname{diag}(t,t^{-1})$,
and $U$ acts trivially on every simple $kN_L(U)$-module. So these modules have dimension~$1$, and
for each of them there is exactly one integer $j$ with $0\leq j<r-1$ such that
$\operatorname{diag}(t,t^{-1})$ acts as multiplication by $t^j$ for every
$t\in\mathbb{F}_r^\times$. Therefore $S\mapsto C_S(U)$ induces a bijection from the set of
isomorphism classes of nonprojective simple $kL$-modules to the set of isomorphism classes of
simple $kN_L(U)$-modules. It is equivariant with respect to the actions of $N$ by conjugation.

By Lemma~\ref{lem:projective}(i) the class $\alpha$ is the inflation of the class
of a normalised $2$-cocycle $\beta$ of $G/L$ with values in $k^\times$, and by the Frattini argument
$G=LN$. We may suppose that $k_\alpha G$ is defined by the inflation of $\beta$ to $G$. Then $k_\alpha L=kL$, and the restriction of every $k_\alpha G$-module to $L$
is a $kL$-module. Let $S$ be a nonprojective simple
$kL$-module, let $G_S$ be the stabiliser of its isomorphism class in $G$, and let $N_S=N\cap G_S$. Then $G_S=LN_S$, and
$N_S$ is the stabiliser of the isomorphism class of $C_S(U)$ in $N$. By
\cite[Theorems~8.14 and~8.15]{Nav} the representation of $L$ on $S$ extends to a projective representation
$\rho$ of $G_S$ such that $\rho(x)\rho(y)=\delta(xL,yL)\rho(xy)$ for all $x,y\in G_S$, where
$\delta$ is a $2$-cocycle of $G_S/L$ with values in $k^\times$. Since $U$ is normal in $N_S$, the
space $C_S(U)$ is invariant under $\rho(N_S)$. Let $\gamma$ be the $2$-cocycle $\beta|_{G_S/L}\,\delta^{-1}$
of $G_S/L$, and let $k_\gamma(G_S/L)\cong k_\gamma(N_S/N_L(U))$ be the twisted group algebra
defined by $\gamma$. For a simple module $Q$ of this algebra the
tensor products $S\otimes_kQ$ and $C_S(U)\otimes_kQ$ are modules for $k_\alpha G_S$ and $k_\alpha
N_S$, respectively. By Clifford theory they induce simple modules of $k_\alpha G$ and $k_\alpha
N$. In this way the isomorphism classes of the modules $Q$ correspond to the isomorphism classes
of simple $k_\alpha G$-modules whose restriction to $L$ has a constituent isomorphic to $S$. They
also correspond to the isomorphism classes of simple $k_\alpha N$-modules whose restriction to $N_L(U)$ has a
constituent isomorphic to $C_S(U)$. We let $S$ run over a set of representatives of the
$N$-orbits on the set of isomorphism classes of nonprojective simple $kL$-modules. Since $G=LN$ and
$L$ fixes every isomorphism class of $kL$-modules, these orbits are the $G$-orbits. Therefore
$\ell(k_\alpha N)$ is the number of isomorphism classes of
simple $k_\alpha G$-modules whose restriction to $L$ has a nonprojective constituent. The
constituents of the restriction of a simple $k_\alpha G$-module to $L$ are conjugate in $G$. As
$|G:L|$ is prime to $p$, a simple $k_\alpha G$-module is projective if and only if its
restriction to $L$ is projective. Therefore the number of the other isomorphism classes of simple
$k_\alpha G$-modules is $z(k_\alpha G)$.
\end{proof}

In the rest of this subsection let $N=N_G(U)$. For a finite $G$-set $\Sigma$ let
$\Sigma^\circ=\{x\in\Sigma:U\cap G_x=1\}$. This set is $N$-invariant. If $J\leq G$, then we
write $C_\Sigma(J)$ for the set of fixed points of $J$ on $\Sigma$.

\begin{lemma}\label{cnt:sets}
Let $\Sigma$ be a finite $G$-set. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $x\in\Sigma$ and $g\in G$. If $x$ and $gx$ lie in $\Sigma\setminus\Sigma^\circ$, then
$gx$ lies in the $N$-orbit of $x$.
\item Suppose that for every $x\in\Sigma\setminus\Sigma^\circ$ the group $U\cap G_x$ is normal in
$G_x$ or has order~$p$, or $G_x$ has a normal subgroup that is isomorphic to
$\mathrm{SL}_2(|U\cap G_x|)$. Then
$z(G,\Sigma)-\ell(N,\Sigma^\circ)=\ell(G,\Sigma)-\ell(N,\Sigma)$.
\item Let $\Sigma_1$ be a finite $G$-set such that $|C_{\Sigma_1}(J)|=|C_\Sigma(J)|$ for every
abelian $p'$-subgroup $J$ of $G$. Then
$\ell(G,\Sigma_1)-\ell(N,\Sigma_1)=\ell(G,\Sigma)-\ell(N,\Sigma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $x$ and $gx$ be as in (i). Then $U\cap G_{gx}$ and ${}^gU\cap G_{gx}$ are Sylow
$p$-subgroups of $G_{gx}$. By Sylow's theorem there is $h\in G_{gx}$ such that
${}^{hg}U$ and $U$ have a nontrivial intersection. Therefore $hg\in N$ and $gx=hgx$,
which proves (i).

To prove (ii), let $x\in\Sigma$. If $p$ does not divide $|G_x|$, then $\ell(k_\alpha
G_x)=z(k_\alpha G_x)$ by \eqref{wt:twist}. Otherwise we may replace $x$ by an element of its
$G$-orbit and suppose that $U\cap G_x\neq1$. By (i) the intersection of this orbit with
$\Sigma\setminus\Sigma^\circ$ is a single $N$-orbit. The normaliser of $U\cap G_x$ in $G_x$ is
$N_x$, since $U$ is the only Sylow $p$-subgroup of $G$ that contains $U\cap G_x$. By
Lemma~\ref{cnt:ti} we have $\ell(k_\alpha G_x)=z(k_\alpha G_x)+\ell(k_\alpha N_x)$. We obtain
$\ell(G,\Sigma)=z(G,\Sigma)+\ell(N,\Sigma\setminus\Sigma^\circ)$, which is (ii).

To prove (iii), we show that $\ell(G,\Sigma)-\ell(N,\Sigma)$ is determined by
the numbers $|C_\Sigma(J)|$ for the abelian $p'$-subgroups $J$ of $G$. Let
$(\widehat{G},\lambda)$ represent $\alpha$, where $\lambda$ also denotes the complex character.
For commuting elements $g,h\in G$ let $\varepsilon(g,h)=\lambda([\hat{g},\hat{h}])$, where
$\hat{g}$ and $\hat{h}$ are inverse images of $g$ and $h$ in $\widehat{G}$. This number does not
depend on the choice of $\hat{g}$ and $\hat{h}$, and $h\mapsto\varepsilon(g,h)$ is a linear
character of $C_G(g)$. Let $H\leq G$. The irreducible Brauer characters of $\widehat{H}$ lying
over $\lambda$ form a basis of the space of all class functions $f$ on the set of $p$-regular
elements of $\widehat{H}$ such that $f(zy)=\lambda(z)f(y)$ for all $z$ in the kernel of
$\widehat{H}\to H$ and all $p$-regular elements $y$ of $\widehat{H}$. Let $g$ be a $p$-regular
element of $H$. The value of $f$ at one inverse image of $g$ determines its values at all
inverse images of conjugates of $g$. This value is $0$ if $\varepsilon(g,h)\neq1$ for some $h\in
C_H(g)$, and it is arbitrary otherwise. Hence $\ell(k_\alpha H)$ is the number of conjugacy
classes of $p$-regular elements $g$ of $H$ with $\varepsilon(g,h)=1$ for all $h\in C_H(g)$. By
the orthogonality relations for the linear characters of $C_H(g)$ we obtain
\[
 \ell(k_\alpha H)=\frac1{|H|}\sum_{(g,h)}\varepsilon(g,h),\qquad
 \ell(H,\Sigma)=\frac1{|H|}\sum_{(g,h)}\varepsilon(g,h)\,
 |C_\Sigma(\langle g,h\rangle)|,
\]
where $(g,h)$ runs over the pairs of commuting elements of $H$ such that $g$ is
$p$-regular. The second formula follows by applying the first to the
stabilisers $H_x$ and summing $\ell(k_\alpha H_x)/|H:H_x|$ over $x\in\Sigma$.

We use the formula for $\ell(H,\Sigma)$ with $H=G$ and with $H=N$. Let $(g,h)$ be a pair of
commuting elements of $G$ such that $g$ is $p$-regular and $p$ divides the order of $h$. The
$p$-part of $h$ lies in exactly one Sylow $p$-subgroup $U_1$ of $G$. Since $g$ and $h$
centralise the $p$-part of $h$, they normalise $U_1$. Moreover, we have $U_1=U$ if and only if
$g$ and $h$ lie in $N$, because $U$ is the only Sylow $p$-subgroup of $N$. Conjugation by
elements of $G$ does not change the summands, and it permutes the $|G:N|$ Sylow $p$-subgroups of
$G$ transitively. Hence the pairs $(g,h)$ such that $p$ divides the order of $h$ contribute the
same number to $\ell(G,\Sigma)$ and to $\ell(N,\Sigma)$. For all other pairs the group $\langle
g,h\rangle$ is an abelian $p'$-group. This proves (iii).
\end{proof}

\begin{corollary}\label{cnt:cosets}
Suppose that $G$ acts by automorphisms on a finite abelian $p$-group $V$. Let $M$ be a
$G$-invariant subgroup of $V$, and let $A$ be a $G$-invariant coset of $M$ in $V$. Then
$\ell(G,A)-\ell(N,A)=\ell(G,M)-\ell(N,M)$.
\end{corollary}

\begin{proof}
Let $J$ be a $p'$-subgroup of $G$, and let $r$ be the length of a $J$-orbit on $A$. As $r$ is
prime to $p$, there is a unique element $a$ of $V$ such that $ra$ is the sum of the elements of
this orbit. We call $a$ the \emph{average} of the elements of the orbit. It lies in $A$ and is
fixed by $J$. Thus $C_A(J)=a+C_M(J)$ and $|C_A(J)|=|C_M(J)|$. The claim now follows from
Lemma~\ref{cnt:sets}(iii).
\end{proof}

\section{Characters induced from two subgroups}\label{nb:section}

We continue with the notation of Section~\ref{wt:section}. Let $J$ be a group that acts on an
abelian group $V_0$. For $b\in V_0$ we write $[b,J]$ for the subgroup generated by the elements
$gb-b$ with $g\in J$. For $B\leq V_0$ we write $[B,J]$ for the sum of the groups $[b,J]$ with
$b\in B$.

For $P\in\mathcal{P}$ let $T_P$ be the set of all $v\in\Lin(P)\setminus\Irr(P/D')$ such that
$O^{p'}(\Out_\F(P))$ fixes $uv-v$ for some $1\neq u\in\Out_D(P)$. Let $P$ and $Q$ be distinct
subgroups in $\mathcal{P}$. By Lemma~\ref{wt:small}(i) we have $P'Q'\leq D'\leq P\cap Q$. We
regard $QP/P$ as a subgroup of $\Out_D(P)$ via the isomorphism $D/P\cong\Out_D(P)$ in
Lemma~\ref{wt:small}(ii).

\begin{lemma}\label{walk:pair}
Let $P,Q\in\mathcal{P}$ be distinct, let $U=\Out_D(P)$, $S=QP/P$, $V=\Lin(P)$ and $W=\Irr(P/D')$,
and let $A=\Irr(P/(P\cap Q))$ and $B=\Irr(P/P'Q')$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $0\neq A\leq W\leq B$, $|A|=|S|$ and $[B,U]\leq W$.
\item If $b\in B\setminus W$, then $[b,S]=A$.
\item Let $v\in V\setminus W$. Then $\Ind_P^D(v)$ is induced from a
linear character of $Q$ if and only if $v\in B$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{wt:small}(i), $P$ and $Q$ are normal in $D$. Since
$P'Q'\leq D'\leq P\cap Q$, we have $A\leq W\leq B$. As $|P|=|Q|$, we also have
$|A|=|P:P\cap Q|=|QP:P|=|S|\neq1$.

Let $b\in B$, and let $1\neq s\in S$ be the image of $x\in Q$. Then
$sb-b\in A\leq W$, because $[P\cap Q,x]\leq Q'$ lies in the kernel of $b$. Since $U$ is
abelian and acts trivially on $W$, we have $(s-1)(ub-b)=(u-1)(sb-b)=0$ for every
$u\in U$. Hence $ub-b\in C_V(s)=W$ by Lemma~\ref{wt:small}(iii). This completes the proof
of (i). Suppose that $b\notin W$. By Lemma~\ref{wt:small}(iii) the elements $sb-b$ with
$s\in S$ are pairwise distinct. Since they lie in $A$ and $|A|=|S|$, we have $[b,S]=A$, which
proves (ii).

For (iii) let $\chi=\Ind_P^D(v)$. By Lemma~\ref{wt:small} it is
irreducible of degree $q=|D:P|=|D:Q|$. If $\chi$ is induced from a linear
character of the normal subgroup $Q$, then $Q'$ lies in the kernel of $\chi$ and
therefore in the kernel of $v$. Conversely, suppose that $v\in B$. As $Q'$ is
normal in $D$, it lies in the kernel of $\chi$. Thus the restriction of $\chi$ to
$Q$ has a linear constituent $w$. By Frobenius reciprocity $\chi$ is a
constituent of $\Ind_Q^D(w)$. Both characters have degree~$q$, and
hence they are equal.
\end{proof}

The following graph is used in the proof of Theorem~\ref{thm:components} to define disjoint sets
of irreducible characters of $D$ that are induced from linear characters of subgroups in
$\mathcal{P}$. Let $\Gamma_0$ be the graph with vertex set $\mathcal{P}$ in which distinct $P$
and $Q$ are adjacent if there are $v\in\Lin(P)\setminus(\Irr(P/D')\cup T_P)$ and
$w\in\Lin(Q)\setminus(\Irr(Q/D')\cup T_Q)$ such that $\Ind_P^D(v)=\Ind_Q^D(w)$. For such $v$ and
$w$ we have $v\in\Irr(P/P'Q')$ and $[v,\Out_D(P)]\leq\Irr(P/D')$ by Lemma~\ref{walk:pair}. For
each $P\in\mathcal{P}$ with a neighbour in $\Gamma_0$ let
\[
 e(P)=\min\{|L|:L\leq D\text{ and }LP'\text{ is a neighbour of }P\text{ in }\Gamma_0\}.
\]
The minimum exists because $P'\leq D'\leq Q$ and $QP'=Q$ for every neighbour $Q$ of $P$
in $\Gamma_0$. If $P$ has no neighbour in $\Gamma_0$, then we set $e(P)=\infty$. The group
$\Out_\F(D)$ acts on $\Gamma_0$, and $e(\delta P)=e(P)$ for every $\delta\in\Out_\F(D)$.

\begin{lemma}\label{nb:order}
Suppose that $P\in\mathcal{P}$ has a neighbour in $\Gamma_0$. Then $P$ has a neighbour $Q$
in $\Gamma_0$ such that $g\Irr(P/(P\cap Q))\cap\Irr(P/P'R')\neq0$ for every $g\in\Out_\F(P)$ and
every neighbour $R$ of $P$ in $\Gamma_0$ with $e(R)\geq e(P)$.
\end{lemma}

\begin{proof}
We choose a subgroup $L$ of $D$ such that $Q=LP'$ is a neighbour of $P$ in $\Gamma_0$ and
$|L|=e(P)$. Let $g\in\Out_\F(P)$, and let $\gamma\in\Aut_\F(P)$ be a representative of $g$.
Since $P'\leq P$, we have $(L\cap P)P'=P\cap Q$. Therefore $\Irr(P/(P\cap Q))$ consists of the
characters in $\Lin(P)$ whose kernel contains $L\cap P$, and $g\Irr(P/(P\cap Q))$ consists of
those whose kernel contains $M=\gamma(L\cap P)$. Let $R$ be a neighbour of $P$ in $\Gamma_0$
such that $g\Irr(P/(P\cap Q))\cap\Irr(P/P'R')=0$. The group $R'$ is normal in $D$ and contained
in $P$. Hence $MR'$ is a subgroup of $P$, and no nontrivial character in $\Lin(P)$ is trivial on
$MR'$. Therefore $MR'P'=P$. Since $P'\leq\Phi(P)$, we obtain $MR'=P$. As $P$ is a neighbour of
$R$ in $\Gamma_0$, this shows that $e(R)\leq|M|=|L\cap P|$. The subgroup $L$ is not contained in
$P$, since otherwise $Q=LP'\leq P$. So $e(R)<|L|=e(P)$.
\end{proof}

For $P\in\mathcal{P}$ let $\mathcal{R}_P$ be the set of all neighbours $R$ of $P$ in
$\Gamma_0$ with $e(R)\geq e(P)$, and let
\begin{equation}\label{nb:set}
 E_P=T_P\cup\bigcup_{R\in\mathcal{R}_P}\bigl(\Irr(P/P'R')\setminus\Irr(P/D')\bigr).
\end{equation}
If an element of $\Aut_\F(D)$ maps $P$ onto $R\in\mathcal{P}$, then it induces an isomorphism from
$\Lin(P)$ to $\Lin(R)$ that maps $\Irr(P/D')$, $T_P$ and $E_P$ onto $\Irr(R/D')$, $T_R$ and
$E_R$, respectively. By Lemma~\ref{wt:restriction}(ii) every element of
$N_{\Out_\F(P)}(\Out_D(P))$ is induced by an element of $\Aut_\F(D)$ that leaves $P$ invariant. So
this normaliser permutes the groups $\Irr(P/P'R')$ with $R\in\mathcal{R}_P$ and leaves $E_P$
invariant.

\section{Actions on abelian \texorpdfstring{$p$}{p}-groups}\label{loc:section}

In this section let $X$ be a finite group, and let $U\in\Syl_p(X)$ be elementary abelian of order
$q=p^m>1$. We suppose that distinct conjugates of $U$ in $X$ intersect trivially. Let $V$ be a
finite abelian $p$-group, written additively, on which $X$ acts on the left by automorphisms, and
suppose that
\begin{equation}\label{loc:fixed}
 C_V(u)=C_V(U)\qquad(1\neq u\in U).
\end{equation}
Let $\alpha\in H^2(X,k^\times)$, and let
\[
\begin{gathered}
 W=C_V(U),\qquad N=N_X(U),\qquad Y=O^{p'}(X),\qquad F=C_V(Y),\\
 T=\{v\in V\setminus W:uv-v\in F\text{ for some }1\neq u\in U\}.
\end{gathered}
\]
The group $Y$ is generated by the conjugates of $U$ in $X$, and $X=YN$ by the Frattini argument.
If $U$ is normal in $X$, then $Y=U$ and $F=W$. We write $\overline{V}=V/F$ and $\bar{x}=x+F$ for
$x\in V$, and for a subset $A$ of $V$ we denote by $\overline{A}$ the image of $A$ in
$\overline{V}$. If $D$ is nonabelian and $P\in\mathcal{P}$, then by Lemma~\ref{wt:small} the
groups $X=\Out_\F(P)$, $U=\Out_D(P)$ and $V=\Lin(P)$ with the class $\alpha_P$ satisfy these
hypotheses, and we have $W=\Irr(P/D')$ and $T=T_P$. If a group $J$ acts on an abelian group $V_0$, then we define
\[
 C^*_{V_0}(J)=\{v\in V_0:[v,J]\leq C_{V_0}(J)\}.
\]

\subsection{The action on \texorpdfstring{$V/F$}{V/F}}

\begin{proposition}\label{loc:compare}
Let $E$ be an $N$-invariant subset of $V\setminus W$ that contains $T$ and is a
union of cosets of $F$, and let $E_1$ be the image of $E\setminus T$ in $\overline{V}$. Then the
following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $c\in E_1$ we have $U\cap X_c=1$.
\item We have
\[
 z(X,V)-\ell(N,E)=\sum_{f\in F/X}\bigl(z(X_f,\overline{V})-\ell(N_f,E_1)\bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
An element $v$ of $V\setminus W$ lies in $T$ if and only if $\bar{v}$ is fixed by a nonidentity
element of $U$. This proves (i).

To prove (ii), we first show that
\begin{equation}\label{loc:fibre}
 z(X,V)=z(X,\overline{V}\times F)+\ell(N,T),
\end{equation}
where $X$ acts diagonally on $\overline{V}\times F$. By \eqref{wt:fibres} applied to the
projections $V\to\overline{V}$ and $\overline{V}\times F\to\overline{V}$, the difference
$z(X,V)-z(X,\overline{V}\times F)$ is the sum of the integers $z(X_c,c)-z(X_c,F)$. Here $c$ runs
over a set of representatives of the $X$-orbits on $\overline{V}$ and is regarded as a coset of
$F$ in $V$. We choose the representatives such that $U\cap X_c\neq1$ if $p$ divides $|X_c|$. Let
$c$ be one of them, let $G=X_c$, and let $U_c=U\cap G$, which is a Sylow $p$-subgroup of $G$. If
$G$ has a fixed point $a$ in $c$, then $x\mapsto a+x$ is an isomorphism of $G$-sets from $F$ to
$c$, and therefore $z(G,c)=z(G,F)$. Suppose that $U_c=1$ or $c\subseteq W$. Then all conjugates
of $U_c$ in $G$ act trivially on $c$. So the length of every $G$-orbit on $c$ is prime to $p$,
and the average of the elements of such an orbit is a fixed point of $G$ in $c$. Hence
$z(G,c)=z(G,F)$ in this case.

Suppose now that $U_c\neq1$ and $c\not\subseteq W$. As $F\leq W$, we have $c\cap W=\varnothing$
and hence $c\subseteq T$. We show that
\begin{equation}\label{loc:mover}
 z(G,c)-z(G,F)=\ell(N_c,c).
\end{equation}
Let $v\in c$. By \eqref{loc:fixed} no nonidentity element of $U_c$ fixes an element of $c$, and
therefore $p$ does not divide $|G_v|$. The group $Y$ acts trivially on $F$ and contains $U_c$. So
$y\mapsto yv-v$ is a homomorphism from $G\cap Y$ to $F$, and its kernel $K$ is a normal
$p'$-subgroup of $G\cap Y$. Since $F$ is a $p$-group, we have $G\cap Y=KU_c$. If $|U_c|\neq p$,
then $U_c$ centralises $K$ by Lemma~\ref{cnt:coprime} applied to $G\cap Y$. In this case $U_c$ is
the only Sylow $p$-subgroup of the normal subgroup $G\cap Y$ of $G$, and it is normal in $G$. As
$U_c$ acts trivially on $F$, we can apply Lemma~\ref{cnt:sets}(ii) to the action of $G$ on $F$. The
normaliser of $U_c$ in $G$ is $N_c$, since $U$ is the only Sylow $p$-subgroup of $X$ that contains
$U_c$. We obtain $z(G,F)=\ell(G,F)-\ell(N_c,F)$. By Corollary~\ref{cnt:cosets} applied to the
action of $G$ on $V$, the right side is equal to $\ell(G,c)-\ell(N_c,c)$. Since
$\ell(G,c)=z(G,c)$ by \eqref{wt:twist}, this proves \eqref{loc:mover}.

The elements $c$ of $\overline{V}$ with $U\cap X_c\neq1$ and $c\not\subseteq W$ are the cosets of
$F$ that are contained in $T$. Let $c$ be one of these cosets, and let $c'$ be an element of the
$X$-orbit of $c$ with $U\cap X_{c'}\neq1$. By Lemma~\ref{cnt:sets}(i) applied to the action of $X$
on $\overline{V}$, it lies in the $N$-orbit of $c$. As $T$ is $N$-invariant, $c'$ is also
contained in $T$. Hence the chosen representatives that are contained in $T$ form a set of
representatives of the $N$-orbits on the set of all cosets of $F$ that are contained in $T$. By
\eqref{wt:fibres} the sum of the integers $\ell(N_c,c)$ over these representatives $c$ is
$\ell(N,T)$, which proves \eqref{loc:fibre}.

If $c\in E_1$, then $N_c$ is a $p'$-group by (i), since $U$ is the only Sylow $p$-subgroup of $N$.
So $N_c$ has a fixed point in the coset $c$, and $c$ and $F$ are isomorphic $N_c$-sets. As
$E\setminus T$ is the inverse image of $E_1$ in $V$, we have $\ell(N,E\setminus
T)=\ell(N,E_1\times F)$ by \eqref{wt:fibres}. By \eqref{loc:fibre} we obtain
\[
 z(X,V)-\ell(N,E)=z(X,\overline{V}\times F)-\ell(N,E_1\times F).
\]
Since $X=YN$ and $Y$ acts trivially on $F$, the $X$-orbits on $F$ are the
$N$-orbits on $F$. Part (ii) follows from \eqref{wt:fibres} applied to the
projections $\overline{V}\times F\to F$ and $E_1\times F\to F$.
\end{proof}

\subsection{The group generated by the Sylow \texorpdfstring{$p$}{p}-subgroups}

\begin{lemma}\label{exc:class}
Suppose that $m\geq2$ and that $U$ is not normal in $X$. Then $Y$ is perfect,
$O_{p'}(Y)=Z(Y)$, and one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The group $Y$ is isomorphic to $\mathrm{PSL}_2(q)$ or $\mathrm{SL}_2(q)$.
\item We have $Y/Z(Y)\cong\mathrm{PSL}_3(4)$ and $q=9$, and $Z(Y)$ is a $2$-group.
\item We have $Y\cong M_{11}$ and $q=9$.
\item We have $Y\cong{}^2\mathsf{F}_4(2)'$ and $q=25$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first show that $O_{p'}(Y)=Z(Y)$. Then we show as in the proof of \cite[Lemma~2.4]{Ea} that
the generalised Fitting subgroup of $Y/Z(Y)$ is a simple group. If $U$ were normal in $Y$, then it would be the only Sylow $p$-subgroup of $X$. So $U$ is not normal in $Y$, and $O_p(Y)=1$
because distinct conjugates of $U$ intersect trivially. Let $K=O_{p'}(Y)$. Since
$m\geq2$, the elementary abelian group $U$ is not cyclic. By Lemma~\ref{cnt:coprime} applied to
$Y$, it centralises $K$, and so do its conjugates, which generate $Y$. As $O_p(Y)=1$, we obtain $K=Z(Y)$.

In this proof let $\overline{Y}=Y/K$ and let $\overline{U}$ be the image of $U$ in
$\overline{Y}$. Since $UK=U\times K$, distinct conjugates of $\overline{U}$ intersect trivially,
and $\overline{U}$ is not normal in $\overline{Y}$. Moreover,
$O_p(\overline{Y})=O_{p'}(\overline{Y})=1$. Hence the generalised Fitting subgroup of
$\overline{Y}$ is a direct product of nonabelian simple groups of order divisible by $p$. As
these simple groups are subnormal in $\overline{Y}$, the group $\overline{U}$ intersects each of
them in a Sylow $p$-subgroup. If $K_1$ and $K_2$ are two of the factors, then $K_2$ centralises
a nonidentity element of $\overline{U}\cap K_1$ and therefore normalises $\overline{U}$. So
$\overline{U}\cap K_2$ is a normal Sylow $p$-subgroup of $K_2$, which is impossible. The
generalised Fitting subgroup of $\overline{Y}$ is therefore a simple group $K_1$.

Since $\overline{U}$ is not normal in $\overline{Y}$ and distinct conjugates of $\overline{U}$
intersect trivially, $N_{\overline{Y}}(\overline{U})$ is a strongly $p$-embedded subgroup of
$\overline{Y}$, see \cite[Definition~A.6]{AKO}. As $\overline{U}$ has rank $m\geq2$, the
possibilities for $K_1$ and $\overline{Y}$ are listed in \cite[Proposition~2.5]{PS}. This
proposition is stated for groups in which every simple section is a known simple group, and by
the classification of finite simple groups it applies to $\overline{Y}$. For $p=2$ the list
follows from the Bender--Suzuki theorem \cite[Satz~1]{Be}. For odd $p$, Gorenstein and Lyons
\cite[(24-1) and p.~317]{GoLy} list the possibilities for $K_1$ when it has $p$-rank at
least~$2$. The group $\overline{U}\cap K_1$ is elementary abelian. This excludes the unitary
groups, the Suzuki groups and the Ree groups in \cite[Proposition~2.5(i)]{PS}, since their Sylow
$p$-subgroups are nonabelian. For the remaining cases we use \cite[Proposition~2.7]{PS} with the
numbering of \cite[Proposition~2.5]{PS}. The group $\overline{U}\cap K_1$ would be cyclic of
order~$p^2$ in cases (iii) and (vi) and extraspecial in cases (viii) and (x). In cases (ii) and
(ix) let $H$ be the subgroup of $K_1$ generated by the normalisers $N_{K_1}(Q)$ with $1\neq
Q\leq\overline{U}\cap K_1$. Then $O_p(H)=1$ by \cite[Proposition~2.7]{PS}. However, each of
these normalisers normalises $\overline{U}$. So $\overline{U}\cap K_1$ is a nontrivial normal
$p$-subgroup of $H$, a contradiction. Hence $K_1$ is isomorphic to $\mathrm{PSL}_2(p^a)$ with
$a\geq2$, to $\mathrm{PSL}_3(4)$ or $M_{11}$ with $p=3$, or to ${}^2\mathsf{F}_4(2)'$ with
$p=5$, and $|\overline{Y}:K_1|$ is prime to $p$ in all these cases. As $\overline{Y}$ is
generated by $p$-elements, $\overline{Y}=K_1$. If $K_1\cong\mathrm{PSL}_2(p^a)$, then
$p^a=|\overline{U}|=q$.

The group $Y/Y'$ is isomorphic to a quotient of the $p'$-group $K$, since $\overline{Y}$ is
perfect. As $Y/Y'$ is also generated by $p$-elements, $Y$ is perfect. Therefore $K$ is
isomorphic to a quotient of the $p'$-part of the Schur multiplier of $\overline{Y}$. By
\cite[pp.~xv--xvi, 18, 23 and~74]{Atlas} this $p'$-part is trivial for $M_{11}$ and
${}^2\mathsf{F}_4(2)'$, is a $2$-group for $\mathrm{PSL}_3(4)$, and has order $\gcd(2,q-1)$ for
$\mathrm{PSL}_2(q)$. If $q$ is odd, then $\mathrm{SL}_2(q)$ is the only perfect central
extension of $\mathrm{PSL}_2(q)$ by a group of order~$2$. This completes the proof.
\end{proof}

\subsection{The groups \texorpdfstring{$\mathrm{SL}_2(q)$ and $\mathrm{PSL}_2(q)$}{SL2(q) and PSL2(q)}}\label{sl:section}

For $t\in\mathbb{F}_q$ let
\[
 u(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\quad
 u^-(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix},\quad
 h(t)=\begin{pmatrix}t&0\\0&t^{-1}\end{pmatrix}\ (t\neq0),\quad
 w=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Let $U^+=\{u(t):t\in\mathbb{F}_q\}$, $U^-=\{u^-(t):t\in\mathbb{F}_q\}$ and
$H=\{h(t):t\in\mathbb{F}_q^\times\}$. We shall use the identities
\begin{equation}\label{sl:weyl}
 h(t)w=u(t)\,u^-(-t^{-1})\,u(t)=u^-(-t^{-1})\,u(t)\,u^-(-t^{-1})\qquad(t\neq0).
\end{equation}
The group $\mathrm{SL}_2(q)$ acts on the space $\mathbb{F}_q^2$ of column vectors by matrix
multiplication. If $J$ is a group isomorphic to $\mathrm{SL}_2(q)$, then an
$\mathbb{F}_pJ$-module is called a \emph{natural $\mathrm{SL}_2(q)$-module} for $J$ if it is
isomorphic to $\mathbb{F}_q^2$ with the action of $J$ given by some isomorphism
$J\to\mathrm{SL}_2(q)$. The construction of the scalar multiplication in the proof of the
following lemma is similar to that in \cite[Chapter~I, Theorem~3.4 and Lemma~3.5]{Tim}. The proof
of this theorem in \cite{Tim} is due to Steinbach, see \cite[p.~37]{Tim}.

\begin{lemma}\label{sl:quadratic}
Suppose that $\mathrm{SL}_2(q)$ acts by automorphisms on a finite abelian $p$-group $V_0$. Let
$F_0=C_{V_0}(\mathrm{SL}_2(q))$, $W^+=C_{V_0}(U^+)$, $W^-=C_{V_0}(U^-)$,
$L^-=W^-\cap C^*_{V_0}(U^+)$ and $L=L^-+wL^-$. Then $L$ is $\mathrm{SL}_2(q)$-invariant, and
there are an $\mathbb{F}_q$-vector space $R$ and an isomorphism $L/F_0\cong R\oplus R$ such
that $\mathrm{SL}_2(q)$ acts on $R\oplus R$ by matrix multiplication, where the elements of
$R\oplus R$ are regarded as column vectors. Under this isomorphism $wL^-/F_0$ and $L^-/F_0$
correspond to the first and to the second summand, respectively.
\end{lemma}

\begin{proof}
The group $H$ normalises $U^+$ and $U^-$, and $w$ interchanges them. Thus $L^-$ is $H$-invariant
and $wL^-=W^+\cap C^*_{V_0}(U^-)$. Let $L_1$ be the $\mathrm{SL}_2(q)$-submodule that is generated
by $L^-$. By the Bruhat decomposition, $\mathrm{SL}_2(q)$ is the union of $U^+HU^-$ and $wHU^-$.
Since $L^-$ is invariant under $HU^-$ and contained in $C^*_{V_0}(U^+)$, we obtain $L_1\leq
L^-+W^+$. So $L_1=L^-+(L_1\cap W^+)\leq C^*_{V_0}(U^+)$. It follows that $L_1\cap W^-=L^-$.
Applying $w$, we obtain $L_1\cap W^+=wL^-$. Therefore $L_1=L$. Since $U^+$ and $U^-$ generate
$\mathrm{SL}_2(q)$, we have $W^+\cap W^-=F_0$. Hence $L/F_0$ is the direct sum of $R=wL^-/F_0$
and $R^-=L^-/F_0$.

For $t\in\mathbb{F}_q$ let $\nu(t)$ and $\nu^-(t)$ be the endomorphisms of $L/F_0$ that
are induced by $u(t)-1$ and $u^-(t)-1$. Then $\nu(t)$ maps $R^-$ to $R$ and $R$ to
$0$, and $\nu^-(t)$ maps $R$ to $R^-$ and $R^-$ to $0$. Thus $\nu(t)$ and $\nu^-(t)$ are
additive in $t$. Let $a\in R$, $c\in R^-$ and $t\neq0$. We apply the first
expression for $h(t)w$ in \eqref{sl:weyl} to $a$ and the second expression to $c$. Since
$h(t)w$ interchanges $R$ and $R^-$, we obtain
\[
 h(t)wa=-\nu^-(t^{-1})a,\quad a=\nu(t)\nu^-(t^{-1})a,\quad
 h(t)wc=\nu(t)c,\quad c=\nu^-(t^{-1})\nu(t)c .
\]
From $h(t)=h(t)w\cdot h(-1)w$ it follows that $h(t)a=\nu(t)\nu^-(1)a$. The right side is
additive in $t$, and $h(tt')=h(t)h(t')$. Therefore $R$ is an $\mathbb{F}_q$-vector space with
$ta=h(t)a$ for $t\neq0$. The map $\nu^-(1)$ is an isomorphism from $R$ to $R^-$, and we write
$(a_1,a_2)$ for $a_1+\nu^-(1)a_2$ with $a_1,a_2\in R$. Then $\nu(t)(a_1,a_2)=(ta_2,0)$. Since
$h(t^{-1})w=wh(t)$, we have $-\nu^-(t)a=h(t^{-1})wa=w(ta)=-\nu^-(1)(ta)$, that is,
$\nu^-(t)(a_1,a_2)=(0,ta_1)$. Hence $u(t)$ and $u^-(t)$ act on $R\oplus R$ by matrix
multiplication, which completes the proof.
\end{proof}

\begin{lemma}\label{loc:opposite}
Suppose that $p$ is odd and that a group $J\cong\mathrm{PSL}_2(q)$ acts by automorphisms on
a finite abelian $p$-group $V_0$, and let $U_1$ and $U_2$ be distinct Sylow $p$-subgroups
of $J$. Let $c\in V_0$ be such that $(s-1)^2c=0$ for every $s\in U_1$. If $c$ is
fixed by a nonidentity element of $U_2$, then $c$ is fixed by a nonidentity
element of $U_1$.
\end{lemma}

\begin{proof}
The group $\mathrm{PSL}_2(q)$ acts $2$-transitively on the set of its Sylow $p$-subgroups. Thus
we may suppose that $J=\mathrm{PSL}_2(q)$ and that $U_1$ and $U_2$ are the images of $U^+$ and
$U^-$. The element $c$ is fixed by the image of $u^-(a^{-1})$ for some $a\in\mathbb{F}_q^\times$.
Let $x=\operatorname{diag}(a,1)$, and let $\mathrm{SL}_2(p)$ act on $V_0$ via the homomorphism
$\mathrm{SL}_2(p)\to J$ that maps $g$ to the image of $xgx^{-1}$. Then $u^-(1)$ fixes $c$, and
$u(1)$ acts as the image $s$ of $u(a)$. Since $(s-1)^2c=0$, the element $c$ lies in the group
$L^-$ of Lemma~\ref{sl:quadratic} applied with $p$ in place of $q$ to this action of
$\mathrm{SL}_2(p)$. The matrix $-1$ acts trivially on $V_0$, and it maps every element of
$L/F_0$ to its negative. As $p$ is odd, we obtain $L=F_0$ and $sc=c$.
\end{proof}

\begin{corollary}\label{loc:pair}
Suppose that $q$ is odd, and let $J$ be a subgroup of $X$ with
$J\cong\mathrm{PSL}_2(q)$. If $U_1$ and $U_2$ are distinct Sylow $p$-subgroups of $J$,
then $C_V(U_2)\cap C^*_V(U_1)=C_V(J)$.
\end{corollary}

\begin{proof}
The groups $U_1$ and $U_2$ are Sylow $p$-subgroups of $X$, and they generate $J$. Let $c\in
C_V(U_2)\cap C^*_V(U_1)$. Then $(s-1)^2c=0$ for every $s\in U_1$. By Lemma~\ref{loc:opposite}
and \eqref{loc:fixed} we have $c\in C_V(U_1)$. Hence $c\in C_V(J)$. The other inclusion is
clear.
\end{proof}

\subsection{The groups \texorpdfstring{$\mathrm{PSL}_3(4)$ and ${}^2\mathsf{F}_4(2)'$}{PSL3(4) and 2F4(2)'}}

\begin{lemma}\label{exc:escape}
Suppose that $m\geq2$ and that $Y/Z(Y)$ is isomorphic to $\mathrm{PSL}_3(4)$ or
${}^2\mathsf{F}_4(2)'$. Then there is $g\in Y$ such that $Y=\langle U,{}^gU\rangle$ and
$gW\cap C^*_V(U)=F$.
\end{lemma}

\begin{proof}
Since $Y$ is not a $p$-group, $U$ is not normal in $X$. By Lemma~\ref{exc:class}, $p\in\{3,5\}$.
Suppose that $E$ is an elementary abelian $2$-subgroup of $Y$ such that $Y=\langle U,E\rangle$,
and that $y$ is an element of $U$ that normalises $E$ and acts irreducibly and nontrivially on
it. Let $1\neq e\in E$. We show that the lemma holds with $g=e$. Let $f=eye^{-1}y^{-1}$. Then
$f\in E$, and $f\neq1$ because $C_E(y)=1$. The group $\langle U,{}^eU\rangle$ contains $f$
and $y$. As $y$ acts irreducibly on $E$, this group contains $E$ and is equal to $Y$. Let $v\in
eW\cap C^*_V(U)$. Then $eye^{-1}v=v$ and $(y-1)^2v=0$. Let $f_1=yfy^{-1}f$. Since $f^2=1$, we
obtain $yv=fv$ and $y^2v=yfv=f_1v$, and hence $(f_1-2f+1)v=0$. The elements $f$ and $f_1$ of $E$
commute, and their squares are $1$. Therefore $0=(f_1-3)(1-f)(f_1-2f+1)v=-8(1-f)v$. Since $p$ is
odd, $yv=fv=v$, and $v\in W$ by \eqref{loc:fixed}. As $v\in eW$, it is also fixed by ${}^eU$.
Therefore $v\in F$, as required. It remains to find $E$ and $y$. For this purpose we may replace
$U$ by a conjugate.

Suppose that $Y\cong{}^2\mathsf{F}_4(2)'$ and $p=5$. By \cite[(vii), p.~76]{GL} there
are a $2$-subgroup $Q$ of ${}^2\mathsf{F}_4(2)$, an involution $z\in Q'$ and an element
$y$ of order~$5$ that centralises $z$ and normalises $Q$, such that $Q'$ is
abelian of order~$2^5$ and $y$ acts nontrivially on $Q'/\langle z\rangle$. The
group $Y$ is the derived subgroup of ${}^2\mathsf{F}_4(2)$ and has index~$2$. Hence $y$ and
$Q'$ are contained in $Y$. Let $E=[Q',y]$. By coprime action $z\notin E$ and
$|E|\leq2^4$. As $y$ acts nontrivially on $E/\Phi(E)$ and $5$ does not divide
$|\mathrm{GL}_3(2)|$, the group $E$ is elementary abelian of order~$2^4$, and $y$
acts irreducibly on it. Let $U$ be a Sylow $5$-subgroup of $Y$ that contains $y$. By
\cite[p.~74]{Atlas} every maximal subgroup of $Y$ whose order is divisible by
$2^4\cdot5^2$ has a normal Sylow $5$-subgroup. If $\langle U,E\rangle\neq Y$, then $U$
is normal in $\langle U,E\rangle$ and $E=[E,y]\leq U\cap E=1$, a
contradiction. Thus $\langle U,E\rangle=Y$.

Suppose that $Y/Z(Y)\cong\mathrm{PSL}_3(4)$ and $p=3$. For distinct $i,j\in\{1,2,3\}$ let
$E_{ij}$ be the image in $\mathrm{PSL}_3(4)$ of the root subgroup
$\{1+a\varepsilon_{ij}:a\in\mathbb{F}_4\}$ of $\mathrm{SL}_3(4)$, where $\varepsilon_{ij}$ is
the matrix with entry $1$ in position $(i,j)$ and all other entries $0$. Let $A$ be the inverse
image of $E_{13}$ in $Y$, and let $Q$ be the inverse image in $Y$ of the image in
$\mathrm{PSL}_3(4)$ of the group of upper unitriangular matrices in $\mathrm{SL}_3(4)$. As
$Q/Z(Y)$ has nilpotency class~$2$, the nilpotency class of $Q$ is at most~$3$, and therefore
$Q'$ is abelian. Since $A=Q'Z(Y)$, the group $A$ is also abelian.

Let $\omega$ be a generator of $\mathbb{F}_4^\times$. We choose $U$ such that its image in
$\mathrm{PSL}_3(4)$ is generated by the images of $\operatorname{diag}(1,\omega,\omega^2)$ and
of the permutation matrix corresponding to the cycle $(1,2,3)$. Let $y$ be the element of $U$
whose image in $\mathrm{PSL}_3(4)$ is the image of $\operatorname{diag}(1,\omega,\omega^2)$.
Then $y$ normalises $A$ and acts on $E_{13}$ without nontrivial fixed points. By coprime action
$A=Z(Y)\times E$ with $E=[A,y]\cong E_{13}$. Therefore $E$ is elementary abelian of order~$4$,
and $y$ acts irreducibly on it. The image of $\langle U,E\rangle$ in $\mathrm{PSL}_3(4)$
contains $E_{13}$ and its conjugates $E_{21}$ and $E_{32}$ under the image of $U$. Since
$[E_{ij},E_{jl}]=E_{il}$ for distinct $i,j,l$, the image of $\langle U,E\rangle$ contains all
the groups $E_{ij}$, which generate $\mathrm{PSL}_3(4)$. Therefore $\langle U,E\rangle Z(Y)=Y$,
and $\langle U,E\rangle=Y$ because $Y$ is perfect.
\end{proof}

\subsection{The group \texorpdfstring{$M_{11}$}{M11}}

By \cite[Chapter~XII, Theorem~1.3]{HB} the group $M_{11}$ acts sharply
$4$-transitively on the set $\{1,\dots,11\}$. We write $Y_i$ for the stabiliser of $i$ in
$Y=M_{11}$, and $Y_{i,j}=Y_i\cap Y_j$ and $Y_{i,j,l}=Y_i\cap Y_j\cap Y_l$.

\begin{lemma}\label{mg:group}
Let $Y=M_{11}$ and let $i,j,l\in\{1,\dots,11\}$ be distinct.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The derived subgroup $Y_i'$ is the only subgroup of index~$2$ of $Y_i$. It is isomorphic to
$\mathrm{PSL}_2(9)$ and acts transitively on the set of points different from $i$.
\item The group $Y_{i,j}$ has a unique Sylow $3$-subgroup $U_{i,j}$. The group
$U_{i,j}$ is elementary abelian of order~$9$, is contained in $Y_i'\cap Y_j'$ and
acts regularly on the set of points different from $i$ and $j$. Every Sylow
$3$-subgroup of $Y$ is $U_{r,s}$ for some distinct points $r$ and $s$.
\item The group $Y_{i,j,l}$ is a quaternion group of order~$8$. Its
intersections with $Y_i'$, $Y_j'$ and $Y_l'$ are its three subgroups of order~$4$.
\item If $g\in Y\setminus Y_i$, then $\langle Y_i',g\rangle=Y$. Moreover,
$\langle U_{i,j},U_{i,l}\rangle=Y_i'$. If $r$ and $s$ are distinct points that are not
in $\{i,j\}$, then $\langle U_{i,j},U_{r,s}\rangle=Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cite[Chapter~XI, Example~1.3(c)]{HB} the points
different from $i$ correspond to the points of the projective line over
$\mathbb{F}_9$ in such a way that $Y_i$ consists of the maps
\[
 z\mapsto\frac{az+b}{cz+d}\quad\text{and}\quad
 z\mapsto\frac{a'z^3+b'}{c'z^3+d'},
\]
where $ad-bc$ is a nonzero square and $a'd'-b'c'$ is a nonsquare in $\mathbb{F}_9$. The maps of
the first kind form a subgroup of index~$2$ that is isomorphic to $\mathrm{PSL}_2(9)$. As this
subgroup is simple and nonabelian, it is equal to $Y_i'$ and is the only subgroup of index~$2$.
This proves (i). Since $Y_i$ is transitive on the points different from $i$, we may suppose that
$j$ corresponds to $\infty$. Then $Y_i'\cap Y_j$ consists of the maps $z\mapsto az+b$ with a
nonzero square $a$. The maps $z\mapsto z+b$ form its unique Sylow $3$-subgroup, which is regular
on $\mathbb{F}_9$. As $Y_i'\cap Y_j$ is normal of index~$2$ in $Y_{i,j}$, the translations form
the unique Sylow $3$-subgroup $U_{i,j}$ of $Y_{i,j}$. By symmetry $U_{i,j}\leq Y_j'$. Since
$|Y|=7920$, part (ii) follows from Sylow's theorem.

For (iii) we may suppose in addition that $l$ corresponds to $0$. Then $Q=Y_{i,j,l}$
consists of the maps $z\mapsto az$ with a nonzero square $a$ and the maps $z\mapsto az^3$ with a
nonsquare $a$. The maps of the first kind form the cyclic group $Q\cap Y_i'$ of order~$4$, and
the square of every map of the second kind is $z\mapsto-z$. Hence $Q$ is a quaternion group of
order~$8$. By symmetry $Q\cap Y_j'$ and $Q\cap Y_l'$ also have order~$4$. An element of order~$3$
of $Y$ has a cycle of length~$3$. Since the action of $Y$ is $3$-transitive, some conjugate $t$
of this element satisfies $ti=j$, $tj=l$ and $tl=i$. Conjugation by $t$ maps $Q\cap Y_i'$ to
$Q\cap Y_j'$ and $Q\cap Y_j'$ to $Q\cap Y_l'$. If two of these three groups are equal, then all
three are equal, and $t$ centralises a generator $g$ of this cyclic group of order~$4$. By (ii)
the element $t$ has exactly two fixed points, and they are different from $i$, $j$ and $l$.
These two points are permuted by $g$ and therefore fixed by $g^2$. Thus the element $g^2\neq1$
fixes at least five points, which is impossible because the action of $Y$ is sharply
$4$-transitive. Therefore the three groups are the three subgroups of order~$4$ of $Q$, which
proves (iii).

Let $J=\langle Y_i',g\rangle$ with $g\in Y\setminus Y_i$. The group $J$ is transitive by (i).
Hence $|Y:J|=|Y_i:J\cap Y_i|\leq2$. As $Y$ is simple by \cite[Chapter~XII, Theorem~1.6]{HB}, we
have $J=Y$. The group $\mathrm{PSL}_2(9)$ is generated by any two distinct Sylow $3$-subgroups.
Thus $\langle U_{i,j},U_{i,l}\rangle=Y_i'$. Finally let $r$ and $s$ be distinct points that are
not in $\{i,j\}$. By (ii) there is $t\in U_{r,s}$ with $ti=j$. As $t$ has order~$3$, we have
$tj\neq i$. The group $\langle U_{i,j},U_{r,s}\rangle$ contains $U_{i,j}$ and
${}^tU_{i,j}=U_{j,tj}$, which generate $Y_j'$. It also contains $t$, which moves $j$. So it is
equal to $Y$.
\end{proof}

Let $\Lambda$ be the $\mathbb{F}_3M_{11}$-module that is induced from the
linear character $Y_1\to\mathbb{F}_3^\times$ with kernel $Y_1'$. It has a basis
$e_1,\dots,e_{11}$ such that $ye_i=\pm e_{yi}$ for $y\in Y$, and an element
$y\in Y_i$ fixes $e_i$ if and only if $y\in Y_i'$. The \emph{support} of an element
$\sum_i\lambda_ie_i$ of $\Lambda$ with $\lambda_i\in\mathbb{F}_3$ is the set of all $i$ such that
$\lambda_i\neq0$.

\begin{lemma}\label{mg:module}
Let $Y=M_{11}$, and let $K$ be a proper submodule of $\Lambda$ that contains $\sum_{u\in
U_{3,4}}ue_1$. Suppose that no nonzero element of $\overline{\Lambda}=\Lambda/K$ is fixed by $Y$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The module $\overline{\Lambda}$ is simple of order~$3^5$, and every coset of $K$ in
$\Lambda$ contains exactly one element whose support has at most two elements.
\item Every endomorphism of the $Y$-module $\overline{\Lambda}$ is a scalar multiple of the
identity.
\item Let $U=U_{1,2}$, $\overline{\Lambda}_0=C_{\overline{\Lambda}}(U)$ and
$\overline{\Lambda}_2=C^*_{\overline{\Lambda}}(U)$. Then $\overline{\Lambda}_0$ is the image of
$\langle e_1,e_2\rangle$ and has order~$9$, and $C_{\overline{\Lambda}}(u)=\overline{\Lambda}_0$
for $1\neq u\in U$. The group $Y_{1,2}$ acts regularly on
$\overline{\Lambda}_2\setminus\overline{\Lambda}_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $11$ divides $|Y|$ and $3$ has order~$5$ modulo~$11$, every elementary abelian $3$-group on
which the simple group $Y$ acts nontrivially has order at least~$3^5$. By Frobenius reciprocity
$Y$ fixes no nonzero element of $\Lambda$, and $\Lambda$ has no quotient of order~$3$ on which
$Y$ acts trivially. So every nonzero submodule and every nonzero quotient of $\Lambda$ has order
at least~$3^5$. By Lemma~\ref{mg:group}(ii) the element $\sum_{u\in U_{3,4}}ue_1$ is a sum of
nine elements $\pm e_i$ with distinct indices $i$. Therefore $K\neq0$, and
$\dim\overline{\Lambda}\in\{5,6\}$. If $L$ is a proper nonzero submodule of
$\overline{\Lambda}$, then $\dim L\geq5$, since $Y$ acts nontrivially on $L$, and
$\dim(\overline{\Lambda}/L)\geq5$, which contradicts $\dim\overline{\Lambda}\leq6$. Hence
$\overline{\Lambda}$ is simple.

By Lemma~\ref{mg:group}(iii), for $j\neq1$ there is an element of $Y_1'\cap Y_j$ that maps $e_j$
to $-e_j$. Thus $C_\Lambda(Y_1')=\langle e_1\rangle$. As $e_1$ generates $\Lambda$, every
endomorphism of the $Y$-module $\Lambda$ is a scalar multiple of the identity. In particular,
$\Lambda$ is indecomposable. The symmetric bilinear form on $\Lambda$ with orthonormal basis
$e_1,\dots,e_{11}$ is $Y$-invariant. Let $K^\perp$ be the orthogonal complement of $K$. Its
dimension is $\dim\overline{\Lambda}$. If $K^\perp$ is not contained in $K$, then
$K+K^\perp=\Lambda$ because $\overline{\Lambda}$ is simple, and by comparing dimensions we
obtain $\Lambda=K\oplus K^\perp$, a contradiction. Therefore $K^\perp\leq K$ and
$2\dim\overline{\Lambda}\leq11$. Hence $\dim\overline{\Lambda}=5$.

Suppose that $K$ contains a nonzero element whose support has $r\leq4$ elements. As $Y$ is
$4$-transitive, for every $i$ with $r\leq i\leq11$ there is an element of $K$ with support
$\{1,\dots,r-1,i\}$. Thus $\overline{\Lambda}$ is generated by the images of
$e_1,\dots,e_{r-1}$, which contradicts $\dim\overline{\Lambda}=5$. If the supports of two
elements of $\Lambda$ have at most two elements, then the support of their difference has at
most four elements. Therefore the $1+22+220=3^5$ elements of $\Lambda$ whose supports have at
most two elements lie in different cosets of $K$, and (i) holds. In the following we represent
the elements of $\overline{\Lambda}$ by these elements of $\Lambda$. A subgroup of $Y$ fixes an
element of $\overline{\Lambda}$ if and only if it fixes the element of $\Lambda$ that represents
it.

Since $C_\Lambda(Y_1')=\langle e_1\rangle$, the group $C_{\overline{\Lambda}}(Y_1')$ is generated
by the image of $e_1$. Hence every endomorphism of the $Y$-module $\overline{\Lambda}$ maps the
image of $e_1$ to a multiple of itself. As $\overline{\Lambda}$ is simple, this proves (ii).

Let $1\neq u\in U$, and let $a\in\Lambda$ represent an element of $C_{\overline{\Lambda}}(u)$.
The support of $a$ is $u$-invariant and has at most two elements. As $u$ has order~$3$ and fixes
no point different from $1$ and $2$, the support is contained in $\{1,2\}$. By
Lemma~\ref{mg:group}(ii) the group $U$ fixes $e_1$ and $e_2$. This proves the first assertion of
(iii).

The $3$-group $U$ fixes a nonzero element of $\overline{\Lambda}/\overline{\Lambda}_0$. Hence
$\overline{\Lambda}_2\neq\overline{\Lambda}_0$. Let
$x\in\overline{\Lambda}_2\setminus\overline{\Lambda}_0$, and suppose that the stabiliser of $x$
in $Y_{1,2}$ is nontrivial. As it intersects $U$ trivially and $|Y_{1,2}:U|=8$, it contains an
involution $y$. By Lemma~\ref{mg:group}(iii) the Sylow $2$-subgroups of $Y_{1,2}$ are quaternion
groups. Hence $y$ is the square of an element of $Y_{1,2}$, and it fixes $e_1$ and $e_2$. Let
$u\in U$. Then $ux-x\in\overline{\Lambda}_0$ and $yuy^{-1}x-x=y(ux-x)=ux-x$. As only the
identity of $U$ fixes $x$, we obtain $yuy^{-1}=u$. Thus $y$ centralises $U$. The involution $y$
fixes at least one of the nine points different from $1$ and $2$. As $U$ is transitive on these
points, $y$ fixes all of them, a contradiction. Hence $Y_{1,2}$ acts semiregularly on
$\overline{\Lambda}_2\setminus\overline{\Lambda}_0$, and $|Y_{1,2}|=72$ divides
$|\overline{\Lambda}_2|-9$. Since $9<|\overline{\Lambda}_2|\leq3^5$, it follows that
$|\overline{\Lambda}_2|=3^4$ and that $Y_{1,2}$ acts regularly on
$\overline{\Lambda}_2\setminus\overline{\Lambda}_0$.
\end{proof}

\subsection{The inequality \texorpdfstring{$z(X,V)>\ell(N,T)$}{z(X,V)>l(N,T)}}

\begin{proposition}\label{strict:mover}
Suppose that $X$ acts faithfully on $V$ and that there is $v\in V\setminus(W\cup T)$ such that
$[v,U]\leq W$. Then $z(X,V)>\ell(N,T)$.
\end{proposition}

\begin{proof}
For $E=T$ the set $E_1$ in Proposition~\ref{loc:compare} is empty. Hence $z(X,V)-\ell(N,T)$ is
the sum of the nonnegative integers $z(X_f,\overline{V})$ with $f\in F/X$, and the summand for
$f=0$ is $z(X,\overline{V})$. So it suffices to find $c\in\overline{V}$ with $z(k_\alpha
X_c)>0$. If $1\neq u\in U$, then $uv-v\in W$, and $uv-v\notin F$ since $v\notin T$. Hence $F\neq
W$, and $U$ acts nontrivially on $\overline{V}$. If $m=1$, then the existence of $c$ follows
from Lemma~\ref{lem:prime} applied to the action of $X$ on $\overline{V}$.

Suppose that $m\geq2$. As $F\neq W$, the group $U$ is not normal in $X$, and
Lemma~\ref{exc:class} applies. The index $|X:Y|$ is prime to $p$. If $Y$ is isomorphic to
$\mathrm{SL}_2(q)$, $M_{11}$ or ${}^2\mathsf{F}_4(2)'$, then $z(k_\alpha X)>0$ by
Lemma~\ref{lem:projective}(i), and we take $c=0$. In the other cases we find $c\in\overline{V}$
such that $p$ does not divide $|Y_c|$. Then $p$ does not divide $|X_c|$, and $z(k_\alpha
X_c)=\ell(k_\alpha X_c)>0$ by \eqref{wt:twist}.

Suppose that $Y\cong\mathrm{PSL}_2(q)$ and that $q$ is odd. Let $c=\bar{v}$. No
nonidentity element of $U$ fixes $c$. Since $[v,U]\leq W$, we have
$(s-1)^2c=0$ for every $s\in U$. By Lemma~\ref{loc:opposite} no nonidentity
element of another Sylow $p$-subgroup of $Y$ fixes $c$.

Suppose that $Y\cong\mathrm{PSL}_3(4)$ and $p=3$. The stabiliser in $Y$ of a point of the
projective plane is a semidirect product $QL$, where $Q\cong\mathbb{F}_4^2$ and
$L\cong\mathrm{SL}_2(4)$ acts on $Q$ by matrix multiplication. For a homomorphism $\psi\colon
Q\to\{1,-1\}$ let $\overline{V}_\psi=\{c\in\overline{V}:xc=\psi(x)c\text{ for every }x\in Q\}$.
Then $\overline{V}$ is the direct sum of the groups $\overline{V}_\psi$. The group $L$ permutes
the $15$ nontrivial homomorphisms $\psi$ transitively. If $\overline{V}_\psi=0$ for all
$\psi\neq1$, then $Q$ and the simple group $Y$ act trivially on $\overline{V}$, a contradiction.
Hence $\overline{V}_\psi\neq0$ for all $\psi\neq1$. Let $s\in L$ have order~$3$. It permutes the
$15$ groups $\overline{V}_\psi$ with $\psi\neq1$ in five orbits of length~$3$. If $s$ fixes an
element of the sum of the three groups in such an orbit, then this element is determined by any
one of its three components. Thus $|\overline{V}:C_{\overline{V}}(s)|\geq3^{10}$. By
\cite[p.~24]{Atlas} all elements of order~$3$ in $Y$ are conjugate, and there are $20160/9=2240$
such elements. As $2240<3^{10}$, there is $c\in\overline{V}$ that is not fixed by any of them.

Suppose finally that $Y/Z(Y)\cong\mathrm{PSL}_3(4)$, $Z(Y)\neq1$ and $p=3$. As $V$ is the direct
sum of $C_V(Z(Y))$ and $[V,Z(Y)]$, and $F\leq C_V(Z(Y))$, the $X$-module $[V,Z(Y)]$ is
isomorphic to a submodule of $\overline{V}$. It is not zero because $X$ acts faithfully on $V$.
Let $V_1$ be a simple $Y$-submodule of $[V,Z(Y)]$. We suppose that every element of $V_1$ is
fixed by an element of order~$3$ of $Y$ and derive a contradiction. Let $|V_1|=3^d$ and
$|C_{V_1}(U)|=3^r$. By \eqref{loc:fixed} every element of $V_1$ is fixed by a Sylow $3$-subgroup
of $Y$. The normaliser of a Sylow $3$-subgroup in $\mathrm{PSL}_3(4)$ has order~$72$ by
\cite[p.~23]{Atlas}. As $Z(Y)$ is a $2$-group, $Y$ has $280$ Sylow $3$-subgroups. So
$3^d\leq280\cdot3^r$, and $d\leq r+5$. By Lemma~\ref{exc:escape} there are two Sylow
$3$-subgroups that generate $Y$. As $C_{V_1}(Z(Y))=0$, no nonzero element of $V_1$ is fixed by
both of them. Hence $2r\leq d$, and therefore $d\leq10$. Let $0\neq x\in V_1$. Since $V_1$ is
simple, $Z(Y)_x$ acts trivially on $V_1$. Hence $Z(Y)_x\neq Z(Y)$, and
$|Y_xZ(Y):Y_x|=|Z(Y):Z(Y)_x|$ is even. The group $Y_xZ(Y)$ contains a Sylow $3$-subgroup of $Y$.
It is different from $Y$ because $Y$ is perfect and $Y_x\neq Y$. By \cite[p.~23]{Atlas} its
image in $\mathrm{PSL}_3(4)$ is contained in a maximal subgroup of index~$56$ or $280$. Thus the
length $|Y:Y_x|$ of the orbit of $x$ is divisible by $2\cdot56=112$. Since this holds for all
nonzero $x\in V_1$, the number $3^d-1$ is divisible by $112$. As $3$ has order~$6$ modulo~$7$
and order~$4$ modulo~$16$, it follows that $12$ divides $d$, which contradicts $1\leq d\leq10$.
\end{proof}

\section{A lower bound for \texorpdfstring{$z(X,V)$}{z(X,V)}}

We continue with the hypotheses and the notation of Section~\ref{loc:section}.
Moreover, let $v\in V$, let $S_0$ be a nontrivial subgroup of $U$, let $\mathcal{B}$ be a
nonempty $N$-invariant set of subgroups of $V$, and let $A=[v,S_0]$. Throughout this
section, except in Corollary~\ref{mod:local}, we suppose that the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $v\notin W\cup T$ and $[v,U]\leq W$.
\item If $B\in\mathcal{B}$, then $W\leq B$ and $[B,U]\leq W$, and there are a
subgroup $S_B\neq1$ of $U$ and a subgroup $A_B$ of $V$ of order~$|S_B|$ such that
$[b,S_B]=A_B$ for every $b\in B\setminus W$.
\item If $g\in Y$ and $B\in\mathcal{B}$, then $gA\cap B\neq0$.
\end{enumerate}
For $P\in\mathcal{P}$ with $\mathcal{R}_P\neq\varnothing$ we shall take $A=\Irr(P/(P\cap Q))$
and $\mathcal{B}=\{\Irr(P/P'R'):R\in\mathcal{R}_P\}$ in the proof of Corollary~\ref{mod:local},
where $Q$ is a neighbour of $P$ in $\Gamma_0$ as in Lemma~\ref{nb:order}. Let $M$ be the
smallest $Y$-invariant subgroup of $V$ that contains $F$ and the groups $[B,U]$ with
$B\in\mathcal{B}$. The group $N$ normalises $Y$ and $U$, leaves $F$ invariant and permutes the
groups $[B,U]$. Hence $M$ is invariant under $X=YN$. We shall determine the $Y$-module
$\overline{M}=M/F$ and use it to prove a lower bound for $z(X,V)$ in
Proposition~\ref{mod:bound}.

\begin{lemma}\label{mod:first}
Let $B\in\mathcal{B}$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The map $u\mapsto uv-v$ is an injective homomorphism from $U$ to $W$. We
have $0\neq A\leq W$ and $A\cap F=0$, and $U$ is not normal in $X$.
\item We have $|B:W|\leq|S_B|\leq q$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $[v,U]\leq W$, the map in (i) is a homomorphism. If $1\neq u\in U$, then $uv-v\notin F$ by
(a). Therefore the map is injective, and its image is contained in $W$ and intersects $F$
trivially. As $A$ is the image of $S_0\neq1$, we have $0\neq A\leq W$ and $A\cap F=0$. In
particular, $F\neq W$, and $U$ is not normal in $X$.

Let $1\neq s\in S_B$. The homomorphism $b\mapsto sb-b$ maps $B$
into $A_B$, and its kernel is $W$ by \eqref{loc:fixed}. Thus $|B:W|\leq|A_B|=|S_B|\leq q$.
\end{proof}

\subsection{The action on \texorpdfstring{$M/F$}{M/F}}

\begin{lemma}\label{mod:invariant}
Suppose that $m\geq2$ and that $Y$ is not isomorphic to $\mathrm{SL}_2(q)$. Then $p=3$,
$q=9$ and $Y\cong M_{11}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{mod:first}(i) the group $U$ is not normal in $X$. Thus $Y$ is one of the groups in
Lemma~\ref{exc:class}. Let $B\in\mathcal{B}$ and $g\in Y$. Since $A\leq W$ and $B\leq C^*_V(U)$,
we have $0\neq gA\cap B\leq gW\cap C^*_V(U)$ by (c). As $gA\cap F=0$, we obtain $gW\cap
C^*_V(U)\neq F$. By Lemma~\ref{exc:escape} the group $Y/Z(Y)$ is not isomorphic to
$\mathrm{PSL}_3(4)$ or ${}^2\mathsf{F}_4(2)'$. If $q$ is odd and $Y\cong\mathrm{PSL}_2(q)$, then
we choose $g\in Y$ with ${}^gU\neq U$ and obtain a contradiction to Corollary~\ref{loc:pair}
for $J=Y$. Hence $Y\cong M_{11}$, $p=3$ and $q=9$.
\end{proof}

\begin{lemma}\label{mod:linear}
Suppose that $m=1$ or $Y\cong\mathrm{SL}_2(q)$. Then $Y/C_Y(\overline{M})\cong\mathrm{SL}_2(q)$,
and $\overline{M}$ is a natural $\mathrm{SL}_2(q)$-module for $Y/C_Y(\overline{M})$.
\end{lemma}

\begin{proof}
Suppose first that $m=1$. Then $S_0=S_B=U$, and $A$ and $A_B$ have order~$p$ for every
$B\in\mathcal{B}$. By (c) the $Y$-invariant subgroup $V_1=\sum_{g\in Y}gA$ is contained in every
$B\in\mathcal{B}$. If $V_1\leq W$, then every conjugate of $U$ in $Y$ acts trivially on $V_1$, and
$A\leq F$, a contradiction. Thus $V_1\not\leq W$, and by (b) we have $[V_1,U]=A_B=[B,U]$ for every
$B\in\mathcal{B}$.

For $g\in Y$ let $L_g=[V_1,{}^gU]=g[V_1,U]$. This group has order~$p$ and is contained in
$C_{V_1}({}^gU)$. Since ${}^gU$ is cyclic, we have $|V_1:C_{V_1}({}^gU)|=p$. Let $g,h\in Y$ be
such that $L_g\leq C_{V_1}({}^hU)$, and let $J=\langle{}^gU,{}^hU\rangle$. Then $J$ acts
trivially on $L_g$, on $(L_g+L_h)/L_g$ and on $V_1/(L_g+L_h)$. Hence $J/C_J(V_1)$ is a
$p$-group. Its order is at most~$p$, since the Sylow $p$-subgroups of $X$ have order~$p$. As
${}^gU$ and ${}^hU$ act nontrivially on $V_1$, they have the same image in $J/C_J(V_1)$. We have
shown that
\begin{equation}\label{mod:lines}
 L_g\leq C_{V_1}({}^hU)\quad\text{implies}\quad
 L_g=L_h\text{ and }C_{V_1}({}^gU)=C_{V_1}({}^hU)\qquad(g,h\in Y).
\end{equation}

Suppose that $L_g=L_1$ for all $g\in Y$. Then $C_{V_1}({}^gU)=C_{V_1}(U)$ for all $g\in Y$ by
\eqref{mod:lines}. It follows that $A\leq C_{V_1}(U)=C_{V_1}(Y)\leq F$, a contradiction.
Therefore there is $g\in Y$ such that $L_g\neq L_1$. Let $V_2=L_1\oplus L_g$. By
\eqref{mod:lines} neither $U$ nor ${}^gU$ acts trivially on $V_2$. The group $U$ acts trivially
on $L_1$ and on $V_2/L_1$, and ${}^gU$ acts trivially on $L_g$ and on $V_2/L_g$. Hence, with
respect to a suitable basis of $V_2$, the group $U$ induces the group of upper unitriangular
matrices, and ${}^gU$ induces the group of lower unitriangular matrices. These two groups
generate $\mathrm{SL}_2(p)$, which acts transitively on the subgroups of order~$p$ of $V_2$.
Thus every subgroup of order~$p$ of $V_2$ is equal to $L_{g'}$ for some $g'\in Y$. Let $h\in Y$.
As $|V_1:C_{V_1}({}^hU)|=p$, we have $C_{V_1}({}^hU)\cap V_2\neq0$. Hence $C_{V_1}({}^hU)$
contains $L_{g'}$ for some $g'\in Y$ with $L_{g'}\leq V_2$, and $L_h=L_{g'}\leq V_2$ by
\eqref{mod:lines}. Thus $V_2=\sum_{h\in Y}L_h$ is $Y$-invariant. The group $Y$ is generated by
conjugates of $U$, which act on $V_2$ with determinant~$1$. Hence $Y$ induces $\mathrm{SL}_2(p)$
on $V_2$, and $V_2\cap F=0$. As $[B,U]=L_1$ for every $B\in\mathcal{B}$, we have $M=F+V_2$ and
$\overline{M}\cong V_2$.

In the rest of the proof let $m\geq2$. We may suppose that $Y=\mathrm{SL}_2(q)$ and $U=U^+$. We
use the matrices $u(t)$, $h(t)$ and $w$ and the groups $U^-$ and $H$ of
Section~\ref{sl:section}. Let $W^-=C_V(U^-)=wW$ and $L^-=W^-\cap C^*_V(U)$. Then $W\cap W^-=F$.
By Lemma~\ref{sl:quadratic} the group $L=L^-+wL^-$ is $Y$-invariant, and there are an
$\mathbb{F}_q$-vector space $R$ and an isomorphism $L/F\cong R\oplus R$ such that $Y$ acts on
$R\oplus R$ by matrix multiplication. Under this isomorphism $wL^-/F$ and $L^-/F$ correspond to
the first and to the second summand, respectively.

For every $B\in\mathcal{B}$ we choose a nonzero element $b\in wA\cap B$, which exists by (c).
Let $B\in\mathcal{B}$. The element $b$ lies in $L^-$, and $b\notin F$ since $wA\cap F=0$. As
$W\cap W^-=F$, we also have $b\notin W$. Moreover, $b+F$ corresponds to $(0,j)$ with $0\neq j\in
R$. Let $M_B$ be the inverse image of $\mathbb{F}_qj\oplus\mathbb{F}_qj$ in $L$. It is
$Y$-invariant, and $M_B/F$ is a natural $\mathrm{SL}_2(q)$-module. In particular, $M_B/F$ is
simple. We have $b\in M_B$ and therefore $A_B=[b,S_B]\leq M_B$, and $[b,U]\not\leq F$. We shall
prove that
\begin{equation}\label{mod:goal}
 [B,U]\leq M_B\quad\text{and}\quad M_B=M_{B'}\qquad(B,B'\in\mathcal{B}).
\end{equation}
Then $F<M\leq M_B$. As $M_B/F$ is simple, $M=M_B$, which proves the lemma.

Suppose first that $p$ is odd. Let $z=-1\in Y$, and let $V_-=\{x\in V:zx=-x\}$.
Then $V=C_V(z)\oplus V_-$, and both summands are $Y$-invariant. For $x\in V$ let
$x_-$ be the component of $x$ in $V_-$. As $z$ centralises $F$ and inverts $M_B/F$,
we have $M_B=F\oplus M_-$ with $M_-=M_B\cap V_-$. If $1\neq u\in U$, then
$(u-1)M_-=C_{M_-}(U)$. By \eqref{loc:fixed} it follows that
\begin{equation}\label{mod:odd}
 (u-1)x\in C_{M_-}(U)\quad\text{implies}\quad x\in M_-+W\qquad(x\in V,\ 1\neq u\in U).
\end{equation}
We have $b-b_-\in F$ and therefore $A_B=[b_-,S_B]\leq C_{M_-}(U)$. If $b'\in B$ and
$1\neq u\in S_B$, then $(u-1)b'\in A_B$. Hence $B\leq M_-+W$ by \eqref{mod:odd}, and
$[B,U]\leq M_-$. The element $a=w^{-1}b$ lies in $A$ and in $M_B$, but not in $F$.
By Lemma~\ref{mod:first}(i) we have $a=(u-1)v$ for some $1\neq u\in S_0$. So
$(u-1)v_-=a_-$ is a nonzero element of $C_{M_-}(U)$, and $v_-\in M_-+W$ by
\eqref{mod:odd}. Therefore $0\neq[v_-,U]\leq M_-$. As $M_-$ is a simple
$Y$-module, it is generated by the groups $g[v_-,U]$ with $g\in Y$. Thus $M_-$ and
$M_B$ do not depend on $B$, and \eqref{mod:goal} holds.

Suppose now that $p=2$. Then $q\geq4$. If $1\neq u\in U$, then $(u-1)(u+1)=u^2-1=0$ on $V$ and
therefore $(u+1)V\leq C_V(u)=W$. Let $1\neq r\in U$. We choose $u\in U\setminus\{1,r\}$. Then
$r-1=r(u+1)-(ru+1)$ maps $V$ to $W$. Therefore $[V,U]\leq W$, and $[V,U^-]\leq W^-$ by
conjugation with $w$. Hence $L^-=W^-$ and $L=W+W^-$. The group $Y$ acts trivially on $V/L$. As
$q>2$, a generator of $H$ fixes no nonzero element of $L/F$, and therefore $C_L(H)=F$. Since
$|H|$ is odd, we have $V=C_V(H)+L$ and $W=F\oplus W_0$ with $W_0=[W,H]$. Let $\rho\colon W\to R$
be the composition of the natural homomorphism $W\to W/F$ with the isomorphism $W/F\cong R$.
Then $\rho$ has kernel $F$ and maps $W_0$ bijectively onto $R$, and $\rho(h(s)x)=s\rho(x)$ for
$x\in W$ and $s\in\mathbb{F}_q^\times$.

Since $p=2$, every $t\in\mathbb{F}_q$ has a unique square root $\sqrt{t}$ in $\mathbb{F}_q$. We
claim that for every $x\in V$ there are $y,z\in R$ such that
\begin{equation}\label{mod:roots}
 \rho\bigl((u(t)-1)x\bigr)=ty+\sqrt{t}\,z\qquad(t\in\mathbb{F}_q).
\end{equation}
For $x\in C_V(H)$ we also claim that we can take $y=0$ and that $(u(1)-1)x\in W_0$. If $x\in L$,
then \eqref{mod:roots} holds with $z=0$, where $y$ is the second component of $x+F$ in $R\oplus
R$. Let $x\in C_V(H)$. The homomorphism $u\mapsto ux-x$ from $U$ to $W$ is $H$-equivariant. As
$q>2$, we have $U=[U,H]$, and the image lies in $[W,H]=W_0$. Let $c=(u(1)-1)x$. For
$s\in\mathbb{F}_q^\times$ we have $u(s^2)=h(s)u(1)h(s)^{-1}$ and therefore $(u(s^2)-1)x=h(s)c$.
So \eqref{mod:roots} holds with $y=0$ and $z=\rho(c)$. The claim follows because $V=C_V(H)+L$.

If $t$ and $t'$ are distinct elements of $\mathbb{F}_q^\times$, then
$t\sqrt{t'}+t'\sqrt{t}=\sqrt{tt'}(\sqrt{t}+\sqrt{t'})\neq0$. Hence $y$ and $z$ in
\eqref{mod:roots} are $\mathbb{F}_q$-linear combinations of $\rho((u(t)-1)x)$ and
$\rho((u(t')-1)x)$. In particular, $y$ and $z$ are uniquely determined by $x$.

Let $B\in\mathcal{B}$, let $j\in R$ be such that $b+F$ corresponds to $(0,j)$, and let
$R_B=\mathbb{F}_qj$. Then
$\rho(M_B\cap W)=R_B$. Let $s\in\mathbb{F}_q^\times$. By (c) there is $a\in A$ with
$0\neq h(s)wa\in B$. As $A\cap F=0$, we have $\rho(a)\neq0$. The coset $h(s)wa+F$
corresponds to $(0,s^{-1}\rho(a))$. Thus $h(s)wa\notin W$, and by (b) we have
\begin{equation}\label{mod:image}
 \rho(A_B)=\{ts^{-1}\rho(a):t\in\mathbb{F}_q,\ u(t)\in S_B\}.
\end{equation}
For $s=1$ we can take $a=w^{-1}b$, and then $\rho(a)=j$. Therefore $\rho(A_B)\leq R_B$, and
$\rho(a)\in R_B$ for every $s$. Moreover, $|\rho(A_B)|=|S_B|=|A_B|$ and hence $A_B\cap F=0$. We
show that $[B,U]\leq M_B$. If $|S_B|=2$, then $B=W+\langle b\rangle$ by
Lemma~\ref{mod:first}(ii), and the claim holds. Suppose that $|S_B|\geq4$. Let $b'\in B$, and
let $y$ and $z$ be as in \eqref{mod:roots} for $x=b'$. If $u(t)\in S_B$, then
$\rho((u(t)-1)b')\in\rho(A_B)\leq R_B$. There are at least three elements
$t\in\mathbb{F}_q^\times$ with $u(t)\in S_B$. Hence $y$ and $z$ lie in $R_B$, and $[b',U]\leq
M_B$. This proves the first part of \eqref{mod:goal}.

Let $y$ and $z$ be as in \eqref{mod:roots} for $x=v$. As $A\cap F=0$, the map
$u\mapsto\rho((u-1)v)$ from $S_0$ to $\rho(A)$ is bijective by Lemma~\ref{mod:first}(i). For
every $B\in\mathcal{B}$ the group $R_B\cap\rho(A)$ contains the nonzero element $\rho(w^{-1}b)$.
Suppose that there are $B_1,B_2\in\mathcal{B}$ such that $R_{B_1}\neq R_{B_2}$, and let
$R_1=R_{B_1}$ and $R_2=R_{B_2}$. Then $R_1\cap R_2=0$. If $R_1\cap\rho(A)$ contains at least two
nonzero elements, then $y,z\in R_1$ and $\rho(A)\leq R_1$, which contradicts
$R_2\cap\rho(A)\neq0$. Hence $R_1\cap\rho(A)$ contains exactly one nonzero element $a_1$. By
symmetry $R_2\cap\rho(A)$ contains exactly one nonzero element $a_2$.

Let $i\in\{1,2\}$ and $B=B_i$. Then $\rho(a)=a_i$ in \eqref{mod:image} for every $s$.
Thus the set of all $t$ with $u(t)\in S_B$ is invariant under multiplication by
$\mathbb{F}_q^\times$. We obtain $S_B=U$ and $\rho(A_B)=R_i$. As $\rho$ is injective on
$A$, the element $a$ does not depend on $s$. Let $b_s=h(s)wa$. By (b) we have
$h(s)A_B=h(s)[wa,U]=[b_s,U]=A_B$. Therefore $A_B$ is $H$-invariant. As $C_W(H)=F$ and
$A_B\cap F=0$, we have $A_B=[A_B,H]\leq W_0$. For $s\in\mathbb{F}_q^\times$ the element
$(u(1)-1)b_s$ lies in $A_B$, and $\rho((u(1)-1)b_s)=s^{-1}a_i$. Since $\rho$ maps $A_B$
bijectively onto $R_i$, every nonzero element of $A_B$ is equal to $(u(1)-1)b_s$ for some
$s\in\mathbb{F}_q^\times$. Therefore $A_B\leq(u(1)-1)L$.

As $R_1\cap R_2=0$, the elements $a_1$ and $a_2$ are distinct. They are equal to
$\rho((u(t)-1)v)$ and $\rho((u(t')-1)v)$ for two distinct elements $u(t)$ and $u(t')$ of $S_0$.
Hence $y,z\in R_1+R_2$. We write $v=v_0+l$ with $v_0\in C_V(H)$ and $l\in L$. The equality
\eqref{mod:roots} holds for $x=v_0$ with $0$ in place of $y$, and it holds for $x=l$ with $0$ in
place of $z$. Since $y$ and $z$ are uniquely determined by $v$, we obtain $\rho((u(1)-1)v_0)=z$.
We also have $(u(1)-1)v_0\in W_0$. Since $\rho$ is injective on $W_0$, it follows that
$(u(1)-1)v_0\in A_{B_1}+A_{B_2}\leq(u(1)-1)L$. Thus $v_0\in L+W=L$ by \eqref{loc:fixed}, and
$v_0\in C_L(H)=F$. Therefore $z=0$ and $\rho(A)\leq\mathbb{F}_qy$. As $a_1$ and $a_2$ lie in
$\mathbb{F}_qy$, we obtain $R_1=R_2$, a contradiction. Hence $M_B$ does not depend on $B$, and
\eqref{mod:goal} holds.
\end{proof}

\begin{lemma}\label{mod:mathieu}
Suppose that $p=3$ and $Y\cong M_{11}$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $B\in\mathcal{B}$ we have $B\leq M+W$.
\item The $Y$-module $\overline{M}$ is isomorphic to a module $\overline{\Lambda}$ as in
Lemma~\ref{mg:module}.
\end{enumerate}
\end{lemma}

\begin{proof}
We may suppose that $Y=M_{11}$ and $U=U_{1,2}$, and we use the notation of
Lemma~\ref{mg:group}. If $x\in V$ and $\bar{x}$ is fixed by $Y$,
then $g\mapsto gx-x$ is a homomorphism from the perfect group $Y$ to $F$. So
$x\in F$, and $C_{\overline{V}}(Y)=0$.

We choose $g\in Y_1'$ with ${}^gU\neq U$. By (b) and (c) there is a nonzero element $x\in A$
such that $gx\in C^*_V(U)$. As $x\in W$, we have $gx\in C_V({}^gU)\cap C^*_V(U)=C_V(Y_1')$ by
Corollary~\ref{loc:pair}. Since $g\in Y_1'$, we obtain $x=g^{-1}(gx)=gx\in C_V(Y_1')$. We write
$x_1$ for this element. By symmetry $A$ contains a nonzero element $x_2$ that is fixed by $Y_2'$.
The groups $Y_1'$ and $Y_2'$ generate $Y$ by Lemma~\ref{mg:group}(iv). By Lemma~\ref{mod:first}(i)
the group $A$ is elementary abelian of order at most~$9$, and $A\cap F=0$. So $A=\langle
x_1\rangle\oplus\langle x_2\rangle$ and $|A|=9$.

Let $c$ and $d$ be distinct points that are not in $\{1,2\}$, and let $g\in Y$ be such that
${}^gU_{c,d}=U$. By (b) and (c) the group $gA\cap C^*_V(U)=g(A\cap C^*_V(U_{c,d}))$ is not zero.
Suppose that $x_1\in C^*_V(U_{c,d})$. The group $U_{1,c}\leq Y_1'$ fixes $x_1$, and $U_{1,c}$
and $U_{c,d}$ are distinct Sylow $3$-subgroups of $Y_c'$. By Corollary~\ref{loc:pair}, $Y_c'$
fixes $x_1$. Thus $\langle Y_1',Y_c'\rangle=Y$ fixes $x_1$, which contradicts $A\cap F=0$. In
the same way $x_2\notin C^*_V(U_{c,d})$. Thus there is $\varepsilon\in\{1,-1\}$ such that
\begin{equation}\label{mod:diagonal}
 A\cap C^*_V(U_{c,d})=\langle y\rangle\quad\text{with}\quad y=x_1+\varepsilon x_2 .
\end{equation}

By Lemma~\ref{mg:group}(ii) there is $t\in U_{c,d}$ that maps $1$ to $2$. Let $i$ be the
image of $2$ under $t$. Since $t$ has order~$3$, we have $i\notin\{1,2\}$ and $ti=1$. We
claim that
\begin{equation}\label{mod:sign}
 t\bar{x}_1=-\varepsilon\bar{x}_2 .
\end{equation}
As $(t-1)^2y=0$ and $3y=0$, we have $(1+t+t^2)y=0$. Let $x=tx_1+\varepsilon x_2$. As $t^3=1$, we
also have $(1+t+t^2)x=(1+t+t^2)y=0$. The group $Y_2'={}^tY_1'$ fixes $tx_1$ and $x_2$. Hence
$x\in C_V(Y_2')$, $tx\in C_V(Y_i')$ and $t^2x\in C_V(Y_1')$. Since $U_{1,i}\leq Y_1'\cap Y_i'$,
the group $U_{1,i}$ fixes $x=-tx-t^2x$. Some element of $U_{1,i}$ moves the point~$2$. Thus
$\langle Y_2',U_{1,i}\rangle=Y$ by Lemma~\ref{mg:group}(iv), and $x\in F$. This proves
\eqref{mod:sign}.

Let $U_{c,d}=\langle t,r\rangle$. In the group algebra $\mathbb{F}_3U_{c,d}$ we have $\sum_{u\in
U_{c,d}}u=(t-1)^2(r-1)^2$. By \eqref{mod:sign}, $\bar{y}=-(t-1)\bar{x}_1$, and $(r-1)^2y=0$ since
$y\in C^*_V(U_{c,d})$. So
\begin{equation}\label{mod:relation}
 \sum_{u\in U_{c,d}}u\bar{x}_1=-(t-1)(r-1)^2\bar{y}=0 .
\end{equation}
By Lemma~\ref{mg:group}(iii) there is $s\in Y_{1,2}\setminus Y_1'$. As $Y_1'$ is normal of
index~$2$ in $Y_1$ and fixes $\bar{x}_1$, the group $Y_1$ fixes $a=\bar{x}_1+s\bar{x}_1$. Hence
there are elements $a_1,\dots,a_{11}$ of $\overline{V}$ with $a_1=a$ and $ga_i=a_{gi}$ for $g\in
Y$. Since $c$ and $d$ are arbitrary distinct points not in $\{1,2\}$ and $s$ fixes $1$ and $2$,
the equality \eqref{mod:relation} also holds for ${}^{s^{-1}}U_{c,d}$ in place of $U_{c,d}$, and
we obtain $\sum_{u\in U_{c,d}}ua=0$. By Lemma~\ref{mg:group}(ii) the sum of the elements $a_i$
with $i\notin\{c,d\}$ is zero. As $Y$ is $2$-transitive, this holds for all $c\neq d$ in
$\{1,\dots,11\}$. If $c$, $d$ and $d'$ are distinct, then the difference of the sums for
$\{c,d\}$ and for $\{c,d'\}$ is $a_{d'}-a_d$. Hence all $a_i$ are equal. Therefore $a$ is fixed
by $Y$, and $a=0$ because $C_{\overline{V}}(Y)=0$. This shows that $s\bar{x}_1=-\bar{x}_1$.
Since $Y_1'$ fixes $\bar{x}_1$, every element of $Y_1\setminus Y_1'$ maps $\bar{x}_1$ to
$-\bar{x}_1$. As $3\bar{x}_1=0$, we may apply Frobenius reciprocity to the
$\mathbb{F}_3Y$-module $\{z\in\overline{V}:3z=0\}$. We obtain a homomorphism of $Y$-modules
$\varphi\colon\Lambda\to\overline{V}$ with $\varphi(e_1)=\bar{x}_1$. The kernel $K$ of $\varphi$
is a proper submodule, and it contains $\sum_{u\in U_{3,4}}ue_1$ by \eqref{mod:relation}. We
regard $\overline{\Lambda}=\Lambda/K$ as a submodule of $\overline{V}$ via the injective
homomorphism induced by $\varphi$. As $C_{\overline{V}}(Y)=0$, Lemma~\ref{mg:module} applies to
$\overline{\Lambda}$.

Let $\overline{\Lambda}_0$ and $\overline{\Lambda}_2$ be the subgroups of $\overline{\Lambda}$
in Lemma~\ref{mg:module}(iii). By \eqref{mod:sign} the image of $e_2$ in $\overline{\Lambda}$ is
$\bar{x}_2$ or $-\bar{x}_2$. Therefore $\overline{A}=\overline{\Lambda}_0$, and
$\overline{\Lambda}_0\leq\overline{W}$. As every element of $\overline{W}\cap\overline{\Lambda}$
is fixed by $U$, we have $\overline{W}\cap\overline{\Lambda}=\overline{\Lambda}_0$. Let
$B\in\mathcal{B}$, let $c$, $d$ and $y$ be as in \eqref{mod:diagonal} and choose $g\in Y$ such
that ${}^gU_{c,d}=U$. As $\bar{y}\in\overline{\Lambda}$ and $gy\in C^*_V(U)$, we have
$g\bar{y}\in\overline{\Lambda}_2$. Since $\bar{y}$ is the image of $e_1+e_2$, $e_1-e_2$ or one
of their negatives, it is not fixed by $U_{c,d}$ by Lemma~\ref{mg:module}(i). Hence
$g\bar{y}\notin\overline{\Lambda}_0$. Let $n\in Y_{1,2}$. Then $n$ normalises $U$, and
${}^{ng}U_{c,d}=U$. Thus $ngA\cap C^*_V(U)=\langle ngy\rangle$ has order~$3$. Its subgroup
$ngA\cap B$ is not zero by (c). Therefore $ngy\in B$. By Lemma~\ref{mg:module}(iii) every
element of $\overline{\Lambda}_2\setminus\overline{\Lambda}_0$ has the form $ng\bar{y}$ with
$n\in Y_{1,2}$. Since these elements generate $\overline{\Lambda}_2$, we have
$\overline{\Lambda}_2\leq\overline{B}$. This gives
\[
 9=|\overline{\Lambda}_2:\overline{\Lambda}_0|\leq|B:W|\leq|S_B|\leq9
\]
by Lemma~\ref{mod:first}(ii). Hence $\overline{B}=\overline{W}+\overline{\Lambda}_2$ and
$[\overline{B},U]=[\overline{\Lambda}_2,U]\leq\overline{\Lambda}$. As
$\overline{\Lambda}_2\neq\overline{\Lambda}_0$, the group $[\overline{B},U]$ is not zero. The
$Y$-module $\overline{M}$ is generated by the groups $[\overline{B},U]$ with $B\in\mathcal{B}$,
and $\overline{\Lambda}$ is simple. Therefore $\overline{M}=\overline{\Lambda}$ and
$\overline{B}\leq\overline{M}+\overline{W}$, which proves the lemma.
\end{proof}

\subsection{An inequality for \texorpdfstring{$M/F$}{M/F}}

Let $\overline{M}_0=C_{\overline{M}}(U)$ and
$\overline{M}_1=C^*_{\overline{M}}(U)\setminus\overline{M}_0$. By Lemma~\ref{mod:invariant} one
of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $m=1$ or $Y\cong\mathrm{SL}_2(q)$.
\item We have $p=3$, $q=9$ and $Y\cong M_{11}$.
\end{enumerate}
In both cases we have
\begin{equation}\label{mod:fixed}
 C_{\overline{M}}(u)=\overline{M}_0\qquad(1\neq u\in U).
\end{equation}
In case (i) the group $U$ acts faithfully on $\overline{M}\cong\mathbb{F}_q^2$ as a Sylow
$p$-subgroup of $\mathrm{SL}_2(q)$ by Lemma~\ref{mod:linear}. Hence \eqref{mod:fixed} holds, and
$\overline{M}_1=\overline{M}\setminus\overline{M}_0$ since $[\overline{M},U]\leq\overline{M}_0$.
In case (ii) the equality~\eqref{mod:fixed} follows from Lemmas~\ref{mod:mathieu}(ii)
and~\ref{mg:module}(iii).

\begin{lemma}\label{mod:compare}
Let $G$ be a subgroup of $X$ that contains $U$. Then
$z(G,\overline{M})\geq\ell(N_G(U),\overline{M}_1)$.
\end{lemma}

\begin{proof}
If $U$ is normal in $G$, then
$z(G,\overline{M})=\ell(N_G(U),\overline{M}\setminus\overline{M}_0)
\geq\ell(N_G(U),\overline{M}_1)$ by Lemma~\ref{cnt:sets}(ii) and \eqref{mod:fixed}. We may
therefore suppose that $U$ is not normal in $G$.

Consider case (i). Suppose first that $G$ has a normal subgroup $L$ with $U\leq L$ that is
mapped isomorphically onto $\mathrm{SL}_2(q)$ by the action on
$\overline{M}\cong\mathbb{F}_q^2$. We argue as in the proof of \cite[Proposition~4.5]{KSST}. The
group $N_L(U)$ has order $q(q-1)$ and acts regularly on $\overline{M}_1$. Let
$x\in\overline{M}_1$, and let $J$ be the stabiliser of $x$ in $N_G(U)$. Then
$\ell(N_G(U),\overline{M}_1)=\ell(k_\alpha J)$ and $N_G(U)=N_L(U)J$. By the Frattini argument
$G=LN_G(U)=LJ$, and $L\cap J=1$. The restriction of $\alpha$ to $G$ is the inflation of a class in
$H^2(G/L,k^\times)$ by Lemma~\ref{lem:projective}(i), and $G/L\cong J$. So $z(k_\alpha
G)\geq\ell(k_\alpha J)$ by Lemma~\ref{lem:projective}(ii). As $G$ is the stabiliser of
$0\in\overline{M}$, we obtain $z(G,\overline{M})\geq z(k_\alpha G)\geq\ell(k_\alpha
J)=\ell(N_G(U),\overline{M}_1)$. If $m\geq2$, then we can take $L=Y$. Indeed,
$Y\cong\mathrm{SL}_2(q)$ acts faithfully on $\overline{M}$ by Lemma~\ref{mod:linear}. Since $U$
is not normal in $G$, the group $G$ contains two distinct Sylow $p$-subgroups of $Y$. They
generate $Y$, and therefore $Y\leq G$.

Suppose now that $m=1$. Let $K$ be the kernel of the action of $G$ on $\overline{M}$. Since
$K\cap U=1$, the group $K$ has order prime to $p$. We regard $U$ as a subgroup of $G/K$. Let
$H=N_G(U)K$. By the Frattini argument $H/K=N_{G/K}(U)$. Let $\Theta$ and $\beta_\theta$ be as in
Lemma~\ref{lem:clifford} for $K\lhd G$, and let $C_\Theta(U)$ be the set of all
$\theta\in\Theta$ that are fixed by $U$. We show that
\begin{equation}\label{mod:kernel}
 \ell(N_G(U),\overline{M}_1)
 =\sum_{\theta\in C_\Theta(U)/H}\ell_{\beta_\theta}(H_\theta/K,\overline{M}_1).
\end{equation}
Let $x\in\overline{M}_1$, and let $J$ be the stabiliser of $x$ in $N_G(U)$. The stabiliser in
$N_G(U)$ of the $U$-orbit of $x$ is $UJ$, and $U\cap J=1$. By \eqref{wt:inflate} we have
$\ell(N_G(U),\overline{M}_1)=\ell(N_G(U),\overline{M}_1/U)$. The group $H$ acts on the set
$\overline{M}_1/U$ of $U$-orbits, its subgroup $U$ fixes every
element of this set, and $N_H(U)=N_G(U)$. Since $|U|=p$, Lemma~\ref{cnt:sets}(ii) applies to
this action, and we obtain
\[
 \ell(N_G(U),\overline{M}_1/U)=\ell(H,\overline{M}_1/U)-z(H,\overline{M}_1/U).
\]
We apply Lemma~\ref{lem:clifford} to the right side. Let $\theta\in\Theta$. If $\theta\notin
C_\Theta(U)$, then $U\cap(H_\theta/K)=1$ because $|U|=p$. In this case $H_\theta/K$ has order
prime to $p$, and
$\ell_{\beta_\theta}(H_\theta/K,\overline{M}_1/U)=z_{\beta_\theta}(H_\theta/K,\overline{M}_1/U)$
by \eqref{wt:twist}. If $\theta\in C_\Theta(U)$, then $U$ is a normal subgroup of $H_\theta/K$
and acts trivially on $\overline{M}_1/U$. Hence
$z_{\beta_\theta}(H_\theta/K,\overline{M}_1/U)=0$ by \eqref{wt:twist}, and
$\ell_{\beta_\theta}(H_\theta/K,\overline{M}_1/U)=\ell_{\beta_\theta}(H_\theta/K,\overline{M}_1)$
by \eqref{wt:inflate}. This proves \eqref{mod:kernel}.

If two elements of $C_\Theta(U)$ lie in the same $G$-orbit, then they lie in the same $H$-orbit
by Lemma~\ref{cnt:sets}(i) applied to the action of $G/K$ on $\Theta$. By
Lemma~\ref{lem:clifford} applied to $G$ and the $G$-set $\overline{M}$ and by \eqref{mod:kernel}
it therefore suffices to prove that
$z_\beta(I,\overline{M})\geq\ell_\beta(N_I(U),\overline{M}_1)$ if $I=G_\theta/K$ and
$\beta=\beta_\theta$ with $\theta\in C_\Theta(U)$. The group $U$ is a Sylow $p$-subgroup of $I$.
If $U$ is normal in $I$, then $\ell_\beta(I,\overline{M}_1)=z_\beta(I,\overline{M}_1)\leq
z_\beta(I,\overline{M})$ by \eqref{mod:fixed} and \eqref{wt:twist}. Suppose that $U$ is not
normal in $I$. Since $G/K$ acts faithfully on $\overline{M}$, we regard $I$ as a subgroup of
$\Aut(\overline{M})$. Let $L\cong\mathrm{SL}_2(p)$ be the group of automorphisms of
$\overline{M}$ induced by $Y$. As $I$ normalises $L$, all conjugates of $U$ in $I$ are contained
in $L$, and any two distinct conjugates generate $L$. Hence $L$ is a normal subgroup of $I$, and
the inequality follows as in the case where $G$ has a normal subgroup $L$, with $I$ and $\beta$
in place of $G$ and $\alpha$.

Consider case (ii). By Lemma~\ref{mod:mathieu}(ii) we may suppose that $\overline{M}$ is a module
$\overline{\Lambda}$ as in Lemma~\ref{mg:module} and that $U=U_{1,2}$. Let $G_0=O^{3'}(G)$. This
is a subgroup of $Y=M_{11}$ that contains $U$ and another Sylow $3$-subgroup $U_{i,j}$ of $Y$.
The groups $U$ and $U_{i,j}$ generate $Y_1'$, $Y_2'$ or $Y$ by Lemma~\ref{mg:group}(iv). By
symmetry we may therefore suppose that $Y_1'\leq G_0$. Then $G_0=Y$ or $G_0\leq Y_1$ by
Lemma~\ref{mg:group}(iv). In the second case $G_0=Y_1'$, since $G_0$ is generated by
$3$-elements. Let $e$ be the image of $e_1$ in $\overline{M}$.

Suppose first that $G_0=Y_1'$. Then $G_0$ fixes $e$. If $x\in\overline{M}_1$, then $u\mapsto
ux-x$ is an injective homomorphism from $U$ to $\overline{M}_0$. Since $|U|=|\overline{M}_0|=9$,
there is $1\neq u\in U$ with $ux-x=e$. So $\overline{M}_1$ is contained in the set $T_1$ of all
$x\in\overline{M}\setminus\overline{M}_0$ such that $ux-x\in C_{\overline{M}}(G_0)$ for some
$1\neq u\in U$. The hypotheses of Section~\ref{loc:section} hold for the action of $G$ on
$\overline{M}$ by \eqref{mod:fixed}. By Proposition~\ref{loc:compare}(ii) with $E=T_1$ we have
$z(G,\overline{M})\geq\ell(N_G(U),T_1)\geq\ell(N_G(U),\overline{M}_1)$.

Suppose now that $G_0=Y$. By \cite[p.~18]{Atlas} the group $M_{11}$ has trivial centre and no
outer automorphisms. Thus $G=Y\times C$ with $C=C_G(Y)$, and by Lemma~\ref{mg:module}(ii) every
element of $C$ acts on $\overline{M}$ as $1$ or $-1$. By Lemma~\ref{lem:projective}(i) the
restriction of $\alpha$ to $G$ is the inflation of a class $\beta\in H^2(C,k^\times)$ along the
projection $G\to C$. The stabiliser of $e$ in $Y$ is $Y_1'\cong\mathrm{PSL}_2(9)$, and some
element of $Y_1$ maps $e$ to $-e$. So $G=YG_e$ and $G_e/Y_1'\cong C$. By
Lemma~\ref{lem:projective}(ii) applied to $G$ and $G_e$ we have $z(G,\overline{M})\geq
z(k_\alpha G)+z(k_\alpha G_e)\geq2\,\ell(k_\beta C)$. On the other hand, $N_G(U)=N_Y(U)\times
C$, and $N_Y(U)$ is the stabiliser in $Y$ of the set $\{1,2\}$. So
$N_G(U)/Y_{1,2}\cong\{1,-1\}\times C$. Let $x\in\overline{M}_1$, and let $J$ be the stabiliser
of $x$ in $N_G(U)$. By Lemma~\ref{mg:module}(iii) the group $Y_{1,2}$ acts regularly on
$\overline{M}_1$. Thus $J\cong\{1,-1\}\times C$, and the restriction of $\alpha$ to $J$ is the
inflation of $\beta$ along the projection to $C$. As $p=3$, the algebra $k_\alpha J$ is
isomorphic to $k_\beta C\times k_\beta C$. Hence $\ell(N_G(U),\overline{M}_1)=\ell(k_\alpha
J)=2\,\ell(k_\beta C)$.
\end{proof}

The inequality in Lemma~\ref{mod:compare} can be an equality. Suppose, for example, that $U\leq
G\leq X$, that $q=p\geq5$, that $\mathrm{SL}_2(p)\leq G\leq\mathrm{GL}_2(p)$ with its natural
action on $\overline{M}$, and that the restriction of $\alpha$ to $G$ is trivial. Then
$z(G,\overline{M})=z(N_G(U),\overline{M})$ by \cite[Proposition~4.5]{KSST}, and
$z(N_G(U),\overline{M})=\ell(N_G(U),\overline{M}_1)$ by \eqref{wt:twist} and \eqref{mod:fixed}.

\subsection{An inequality for \texorpdfstring{$V$}{V}}

\begin{proposition}\label{mod:bound}
Let $E=T\cup\bigcup_{B\in\mathcal{B}}(B\setminus W)$. Then $z(X,V)\geq\ell(N,E)$.
\end{proposition}

\begin{proof}
The set $E$ is $N$-invariant because $N$ permutes the groups in $\mathcal{B}$. As $F\leq W\leq
B$ for every $B\in\mathcal{B}$, it is a union of cosets of $F$. Let $E_1$ be the image of
$E\setminus T$ in $\overline{V}$. By Proposition~\ref{loc:compare}(ii) it suffices to show that
$z(X_f,\overline{V})\geq\ell(N_f,E_1)$ for every $f\in F$. Let $f\in F$ and $G=X_f$. Then $U\leq
Y\leq G$ and $N_f=N_G(U)$. Let $\mathcal{C}$ be the set of all cosets of $\overline{M}$ in
$\overline{V}$ that contain an element of $E_1$.

For each $c\in E_1$ there is $B\in\mathcal{B}$ with $c\in\overline{B}$. Since $[B,U]\leq M$ for
every $B\in\mathcal{B}$, the group $U$ leaves every coset in $\mathcal{C}$ invariant. If two
elements of $\mathcal{C}$ lie in the same $G$-orbit, then they lie in the same $N_f$-orbit by
Lemma~\ref{cnt:sets}(i) applied to the action of $G$ on $\overline{V}/\overline{M}$. By
\eqref{wt:fibres} applied to the $G$-equivariant map $\overline{V}\to\overline{V}/\overline{M}$
and to the $N_f$-equivariant map $E_1\to\mathcal{C}$ we have
\[
 z(G,\overline{V})\geq\sum_{C\in\mathcal{C}/N_f}z(G_C,C),\qquad
 \ell(N_f,E_1)=\sum_{C\in\mathcal{C}/N_f}\ell\bigl(N_{G_C}(U),E_1\cap C\bigr),
\]
where $G_C$ is the stabiliser of $C$ in $G$. Hence it suffices to show that
$z(G_C,C)\geq\ell(N_{G_C}(U),E_1\cap C)$ for every $C\in\mathcal{C}$.

Suppose first that $m=1$ or $Y\cong\mathrm{SL}_2(q)$. Then $\overline{M}_1=\overline{M}\setminus
\overline{M}_0$. Let $C^\circ=\{c\in C:U\cap X_c=1\}$. By Proposition~\ref{loc:compare}(i) we have
$E_1\cap C\subseteq C^\circ$. It therefore suffices to show that
\begin{equation}\label{mod:coset}
 z(G_C,C)\geq\ell(N_{G_C}(U),C^\circ).
\end{equation}
If $G_C$ has a fixed point $a$ in $C$, then $x\mapsto a+x$ is an isomorphism of $G_C$-sets from
$\overline{M}$ to $C$. By \eqref{mod:fixed} it maps $\overline{M}_1$ onto $C^\circ$, and
\eqref{mod:coset} follows from Lemma~\ref{mod:compare}. If $U$ is normal in $G_C$, then
\eqref{mod:coset} is an equality by Lemma~\ref{cnt:sets}(ii). In the rest of the proof of
\eqref{mod:coset} we suppose that $G_C$ has no fixed point in $C$ and that $U$ is not normal in
$G_C$. We show that Lemma~\ref{cnt:sets}(ii) applies to the actions of $G_C$ on $C$ and on
$\overline{M}$. By Corollary~\ref{cnt:cosets} and Lemma~\ref{mod:compare} we then have
\[
 z(G_C,C)-\ell\bigl(N_{G_C}(U),C^\circ\bigr)
 =z(G_C,\overline{M})-\ell\bigl(N_{G_C}(U),\overline{M}_1\bigr)\geq0 .
\]
If $m=1$, then $|U|=p$, and Lemma~\ref{cnt:sets}(ii) applies to both actions. Suppose that $m\geq2$. By
Lemma~\ref{mod:linear} we may suppose that $Y=\mathrm{SL}_2(q)$, that $U=U^+$ and that $\overline{M}=\mathbb{F}_q^2$ with the action of $Y$
by matrix multiplication, and we use the notation of Section~\ref{sl:section}. As $U$ is not
normal in $G_C$ and $Y$ is generated by any two distinct Sylow $p$-subgroups, we have $Y\leq
G_C$. If $p$ is odd, then the element $-1$ of $Y$ has order~$2$ and fixes only the zero element of
$\overline{M}$. So it has exactly one fixed point in $C$. As $-1$ is the only involution in
the normal subgroup $Y$ of $G_C$, it lies in the centre of $G_C$. Therefore $G_C$ fixes this
point, a contradiction. Hence $p=2$ and $q\geq4$.

The group $H$ has order $q-1>1$ and fixes only the zero element of $\overline{M}$. Hence it has
exactly one fixed point $c_0$ in $C$. Since $w$ normalises $H$, it fixes $c_0$. Let $1\neq u\in U$.
Since $u^2=1$ and $\overline{M}$ has exponent~$2$, we have $u(uc_0-c_0)=c_0-uc_0=uc_0-c_0$, and
$uc_0-c_0\in\overline{M}_0$ by \eqref{mod:fixed}. In particular, there is $a\in\mathbb{F}_q$ such that $u(1)c_0-c_0=(a,0)$. For
$s\in\mathbb{F}_q^\times$ we have $h(s)u(1)h(s)^{-1}=u(s^2)$ and therefore
$u(s^2)c_0-c_0=(sa,0)$. If $a=0$, then $U$ and $w$ fix $c_0$. In this case $c_0$ is the only fixed
point of $Y=\langle U,w\rangle$ in $C$, since $C_{\overline{M}}(Y)=0$. As $Y$ is normal in $G_C$, the group
$G_C$ fixes $c_0$, a contradiction. So $a\neq0$. Let $c=c_0+(y_1,y_2)$ be an arbitrary element of
$C$. Then $u(s^2)c-c=(sa+s^2y_2,0)$ for $s\in\mathbb{F}_q^\times$, and this is zero for at most
one $s$. Hence $|U\cap X_c|\leq2$, and Lemma~\ref{cnt:sets}(ii) applies to $C$. Let
$x\in\overline{M}$ be such that $U\cap X_x\neq1$. If $x=0$, then the stabiliser of $x$ in $G_C$ is
$G_C$, which has the normal subgroup $Y=\mathrm{SL}_2(q)$. If $x\neq0$, then
$x\in\overline{M}_0$ by \eqref{mod:fixed}. In this case $Y_x=U$, and $U$ is normal in the
stabiliser of $x$ in $G_C$ because $Y$ is normal in $G_C$. Hence
Lemma~\ref{cnt:sets}(ii) applies to $\overline{M}$, and \eqref{mod:coset} holds.

Suppose now that $Y\cong M_{11}$. There are $B\in\mathcal{B}$ and $b\in B$ such that
$C=\bar{b}+\overline{M}$. As $B\leq M+W$ by Lemma~\ref{mod:mathieu}(i), the coset $C$ contains
the image $c$ of an element of $W$. Since $U$ fixes $c$, the length of the $G_C$-orbit of $c$ is
prime to $p$. The average $c_0$ of the elements of this orbit is a fixed point of $G_C$ in $C$.
So $x\mapsto c_0+x$ is an isomorphism of $G_C$-sets from $\overline{M}$ to $C$. Let $c_1\in
E_1\cap C$ and $x=c_1-c_0$. For $u\in U$ the element $ux-x=uc_1-c_1$ is the image of an element
of $W$, because $[B,U]\leq W$ for every $B\in\mathcal{B}$. So $ux-x\in\overline{M}_0$. As $c_1$
is not fixed by $U$, we have $x\in\overline{M}_1$. Therefore
\[
 z(G_C,C)=z(G_C,\overline{M})\geq\ell\bigl(N_{G_C}(U),\overline{M}_1\bigr)
 \geq\ell\bigl(N_{G_C}(U),E_1\cap C\bigr)
\]
by Lemma~\ref{mod:compare}.
\end{proof}

\begin{corollary}\label{mod:local}
Suppose that $D$ is nonabelian. Let $P\in\mathcal{P}$, and let $E_P$ be the set in
\eqref{nb:set}. Then $z(\Out_\F(P),\Lin(P))\geq\ell(N_{\Out_\F(P)}(\Out_D(P)),E_P)$.
\end{corollary}

\begin{proof}
If $\mathcal{R}_P=\varnothing$, then $E_P=T_P$, and the claim follows from
Proposition~\ref{loc:compare}(ii) with $E=T_P$. Suppose that $\mathcal{R}_P\neq\varnothing$. Let
$Q$ be a neighbour of $P$ in $\Gamma_0$ as in Lemma~\ref{nb:order}, and let $S_0=QP/P$. By the
definition of $\Gamma_0$ there are $v\in\Lin(P)\setminus(\Irr(P/D')\cup T_P)$ and
$w\in\Lin(Q)\setminus(\Irr(Q/D')\cup T_Q)$ such that $\Ind_P^D(v)=\Ind_Q^D(w)$. Then
$[v,S_0]=\Irr(P/(P\cap Q))$ by Lemma~\ref{walk:pair}. Let
$\mathcal{B}=\{\Irr(P/P'R'):R\in\mathcal{R}_P\}$. This set is invariant under
$N_{\Out_\F(P)}(\Out_D(P))$. For every $B\in\mathcal{B}$ we choose $R\in\mathcal{R}_P$ with
$B=\Irr(P/P'R')$, and we let $S_B=RP/P$ and $A_B=\Irr(P/(P\cap R))$. The conditions (a), (b) and
(c) hold by Lemmas~\ref{walk:pair} and~\ref{nb:order}. Hence the claim follows from
Proposition~\ref{mod:bound}.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{thm:section}

We continue with the notation of Sections~\ref{wt:section} and~\ref{nb:section}. Let $\Gamma$ be
the graph with vertex set $\mathcal{P}$ in which distinct $P$ and $Q$ are adjacent if some
$\chi\in\Irr_{n-m}(D)$ is induced from a linear character of $P$ and from a linear character of
$Q$. By Lemma~\ref{wt:small}(iv) the graph $\Gamma_0$ of Section~\ref{nb:section} is a subgraph
of $\Gamma$. The group $\Out_\F(D)$ acts on $\Gamma$ and on the set $\pi_0(\Gamma)$ of its
connected components.

\begin{theorem}\label{thm:components}
Let $\mathcal{X}_0$ be the set of all $\chi\in\Irr_{n-m}(D)$ that are not induced
from a linear character of any $P\in\mathcal{P}$. Then
\[
 \md(\F,\alpha,n-m)\geq|\pi_0(\Gamma)/\Out_\F(D)|
 +\sum_{\chi\in\mathcal{X}_0/\Out_\F(D)}\ell(k_{\alpha_D}\Out_\F(D)_\chi).
\]
\end{theorem}

\begin{proof}
For $P\in\mathcal{P}$ let
\[
 \mathcal{X}_P=\{\Ind_P^D(v):v\in\Lin(P)\setminus(\Irr(P/D')\cup E_P)\}.
\]
Let $R\in\mathcal{R}_P$, and let $\chi\in\Irr_{n-m}(D)$ be induced from a linear character of
$R$. If $v\in\Lin(P)$ and $\Ind_P^D(v)=\chi$, then $v\notin\Irr(P/D')$, since the elements of
$\Irr(P/D')$ are $D$-invariant. Hence $v\in\Irr(P/P'R')\setminus\Irr(P/D')\subseteq E_P$ by
Lemma~\ref{walk:pair}(iii), and $\chi\notin\mathcal{X}_P$. Suppose now that
$\chi\in\mathcal{X}_P\cap\mathcal{X}_R$ for some distinct $P,R\in\mathcal{P}$. As $T_P\subseteq
E_P$ and $T_R\subseteq E_R$, the subgroups $P$ and $R$ are adjacent in $\Gamma_0$. By symmetry
we may suppose that $e(P)\leq e(R)$. Then $R\in\mathcal{R}_P$, a contradiction. Thus the sets
$\mathcal{X}_P$ with $P\in\mathcal{P}$ are disjoint.

Let $\mathcal{X}_1=\Irr_{n-m}(D)\setminus\bigcup_{P\in\mathcal{P}}\mathcal{X}_P$. Since
$\delta\mathcal{X}_P=\mathcal{X}_{\delta P}$ for $\delta\in\Out_\F(D)$, the map from
$\Irr_{n-m}(D)\setminus\mathcal{X}_1$ to $\mathcal{P}$ that maps the characters in
$\mathcal{X}_P$ to $P$ is $\Out_\F(D)$-equivariant. By \eqref{wt:fibres} and
Lemma~\ref{wt:pairs},
\[
\begin{aligned}
 \ell\bigl(\Out_\F(D),\Irr_{n-m}(D)\setminus\mathcal{X}_1\bigr)
 &=\sum_{P\in\mathcal{P}/\Out_\F(D)}\ell\bigl(\Out_\F(D)_P,\mathcal{X}_P\bigr)\\
 &=\sum_{P\in\mathcal{P}/\Out_\F(D)}
  \ell\bigl(N_{\Out_\F(P)}(\Out_D(P)),\Lin(P)\setminus(\Irr(P/D')\cup E_P)\bigr).
\end{aligned}
\]
It follows from \eqref{wt:formula} that
\begin{equation}\label{thm:formula}
\begin{aligned}
 &\md(\F,\alpha,n-m)=\ell\bigl(\Out_\F(D),\mathcal{X}_1\bigr)\\
 &\quad+\sum_{P\in\mathcal{P}/\Out_\F(D)}\Bigl(z\bigl(\Out_\F(P),\Lin(P)\bigr)
  -\ell\bigl(N_{\Out_\F(P)}(\Out_D(P)),E_P\bigr)\Bigr).
\end{aligned}
\end{equation}
By Corollary~\ref{mod:local} each difference on the right is nonnegative. Each
$\Out_\F(D)$-orbit on $\mathcal{X}_1$ contributes a positive integer to
$\ell(\Out_\F(D),\mathcal{X}_1)$, since every twisted group algebra has a simple module. We have
$\mathcal{X}_0\subseteq\mathcal{X}_1$, and the $\Out_\F(D)$-orbits on $\mathcal{X}_0$ contribute
the sum in the theorem.

Let $\mathcal{Q}$ be a connected component of $\Gamma$. If $\chi\in\Irr_{n-m}(D)$ is induced
from a linear character of a subgroup in $\mathcal{Q}$ and $\chi=\Ind_R^D(w)$ with
$R\in\mathcal{P}$ and $w\in\Lin(R)$, then $R\in\mathcal{Q}$. We show that $\mathcal{Q}$ contains
a subgroup $P$ such that $z(\Out_\F(P),\Lin(P))>\ell(N_{\Out_\F(P)}(\Out_D(P)),E_P)$ or such
that some character in $\mathcal{X}_1$ is induced from a linear character of $P$. In either case
an $\Out_\F(D)$-orbit on $\mathcal{P}$ or on $\mathcal{X}_1\setminus\mathcal{X}_0$ contributes a
positive integer to \eqref{thm:formula}. Since this orbit determines the $\Out_\F(D)$-orbit of
$\mathcal{Q}$, the theorem follows. For every $P\in\mathcal{P}$ the group $\Out_\F(P)$ acts
faithfully on $\Lin(P)$ by Lemma~\ref{wt:small}(iii), as required in
Proposition~\ref{strict:mover}.

Suppose that no character in $\mathcal{X}_1$ is induced from a linear character of a subgroup in
$\mathcal{Q}$. We first show that there are $P\in\mathcal{Q}$ and
$v\in\Lin(P)\setminus(\Irr(P/D')\cup E_P)$ with $[v,\Out_D(P)]\leq\Irr(P/D')$. Let
$Q\in\mathcal{Q}$. As $\Irr(Q/D')\neq\Lin(Q)$, the $p$-group $\Out_D(Q)$ fixes a nonzero element
$w+\Irr(Q/D')$ of $\Lin(Q)/\Irr(Q/D')$. By assumption $\Ind_Q^D(w)$ lies in $\mathcal{X}_P$ for
some $P\in\mathcal{Q}$. Let $v\in\Lin(P)\setminus(\Irr(P/D')\cup E_P)$ be such that
$\Ind_P^D(v)=\Ind_Q^D(w)$. If $P=Q$, then $v$ and $w$ are conjugate under $\Out_D(P)$. Otherwise
$v\in\Irr(P/P'Q')$ by Lemma~\ref{walk:pair}(iii). In both cases $[v,\Out_D(P)]\leq\Irr(P/D')$.

We choose such $P$ and $v$ with $e(P)$ maximal. Suppose that there is $R\in\mathcal{R}_P$. Then
some $\chi\in\Irr_{n-m}(D)$ is induced from a character in $\Lin(P)\setminus(\Irr(P/D')\cup
T_P)$ and from a character in $\Lin(R)\setminus(\Irr(R/D')\cup T_R)$. We have
$\chi\notin\mathcal{X}_P$. By assumption $\chi\in\mathcal{X}_S$ for some $S\in\mathcal{Q}$
different from $P$. As $T_S\subseteq E_S$, the subgroups $P$ and $S$ are adjacent in $\Gamma_0$.
Let $v'\in\Lin(S)\setminus(\Irr(S/D')\cup E_S)$ be such that $\Ind_S^D(v')=\chi$. By
Lemma~\ref{walk:pair}(iii) it lies in $\Irr(S/S'P')$. Hence $[v',\Out_D(S)]\leq\Irr(S/D')$ by
Lemma~\ref{walk:pair}(i), and $e(S)\leq e(P)$ by the choice of $P$. Therefore
$P\in\mathcal{R}_S$ and $\chi\notin\mathcal{X}_S$, a contradiction. This shows that
$\mathcal{R}_P=\varnothing$ and $E_P=T_P$. Now
$z(\Out_\F(P),\Lin(P))>\ell(N_{\Out_\F(P)}(\Out_D(P)),E_P)$ by Proposition~\ref{strict:mover}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Part~(i) is contained in Theorem~\ref{wt:boundary}(i). If $\mathcal{P}\neq\varnothing$, then
$\Gamma$ has a connected component. Otherwise $\mathcal{X}_0=\Irr_{n-m}(D)\neq\varnothing$ by the
definition of $m$. In both cases $\md(\F,\alpha,n-m)\geq1$ by Theorem~\ref{thm:components}.
\end{proof}

\begin{remark}\label{rem:projective}
Let $B$ be a block of a finite group $G$ with defect group $D$, where $D$ may be abelian. Let $Z$
be a central $p$-subgroup of $G$, and let $\lambda\in\Irr(Z)$. Then $Z\leq D$. Let
$\Irr(B\mid\lambda)$ be the set of ordinary irreducible characters in $B$ that lie over $\lambda$,
and let $\Irr(D\mid\lambda)$ be the set of irreducible characters of $D$ that lie over $\lambda$.
By the projective version of the Eaton--Moret\'o conjecture for $B$ and $\lambda$ we mean the
following statement. The smallest positive height of a character in $\Irr(B\mid\lambda)$ is equal
to the smallest positive integer $r$ such that $\Irr(D\mid\lambda)$ contains a character of
degree~$p^r$, where each of the two numbers is $\infty$ if there is no such character. If $Z=1$,
then this is the original conjecture \cite[Conjecture~A]{EM}.

Suppose first that $\lambda$ does not extend to $D$. By a theorem of Murai
\cite[Theorem~2.3]{Mu} applied to the normal subgroup $Z$ of $G$ and the character $\lambda$, the
smallest height of a character in $\Irr(B\mid\lambda)$ is equal to the smallest integer $r\geq0$
such that $\Irr(D\mid\lambda)$ contains a character of degree~$p^r$. This integer is positive, because $\Irr(D\mid\lambda)$ contains no linear character. Hence the projective
version holds for $B$ and $\lambda$.

Suppose now that $\lambda$ extends to $D$. Since $Z$ is central in $G$, it is contained in the centre
of the fusion system of $B$. By a lemma of Kessar and Linckelmann \cite[Lemma~2]{KL}, which is
implicit in the proof of \cite[Theorem~3]{Sam}, there is an extension $\eta$ of $\lambda$ to $D$
whose kernel contains the focal subgroup of this fusion system. By \cite[Remark~9]{KL}, the $*$-construction of Brou\'e and Puig \cite[Corollary, p.~307]{BP} yields a
bijection $\chi\mapsto\eta*\chi$ from $\Irr(B\mid1_Z)$ to $\Irr(B\mid\lambda)$. This bijection
preserves degrees. Multiplication by $\eta$ is a bijection from $\Irr(D\mid1_Z)$ to
$\Irr(D\mid\lambda)$ that preserves degrees. By \cite[Theorem~9.10]{Nav} the set $\Irr(B\mid1_Z)$
consists of the ordinary irreducible characters in a block $\overline{B}$ of $G/Z$ with defect group
$D/Z$. These characters have the same height in $B$ and in $\overline{B}$, because
$|G:D|=|G/Z:D/Z|$. Hence the projective version for $B$ and $\lambda$ is equivalent to the original
conjecture for $\overline{B}$. If $\overline{B}$ satisfies the ordinary weight conjecture, then both
hold by Theorem~\ref{main} for nonabelian $D/Z$ and by \cite[Proposition~2.7]{KLLS} for abelian
$D/Z$.
\end{remark}

\section{Normal chains}\label{sec:chains}

\begin{proof}[Proof of Theorem~\ref{main:chains}]
For a saturated fusion system $\E$ and an $\E$-compatible family
$\beta$, let $\md^*(\E,\beta)$ be the integer that we obtain from
\eqref{wt:coefficient} by replacing $\Irr_d(P)$ by the set $\Cl(P)$ of
conjugacy classes of $P$ for each $P$, as in \cite[pp.~3--4 and~(7.2)]{KLLS}. By
\cite[Theorem~1.1]{KLLS}, we have $\kk(\E,\beta)=\md^*(\E,\beta)$. In the
proof of (i) we write $M(\E,\beta)=\md^*(\E,\beta)$, and in the proof of
(ii) we fix $d$ and write $M(\E,\beta)=\md(\E,\beta,d)$. In both cases we
have to prove that
\[
 M(\F,\alpha)=\sum_{\sigma\in\mathcal{S}}(-1)^{|\sigma|}
 M(N_\F(\sigma),\alpha(\sigma)).
\]
For each $\E$-centric subgroup $Q$ let $M_Q(\E,\beta)$ be the summand for $Q$ in the formula for
$M(\E,\beta)$. Thus in (ii) we have $M_Q(\E,\beta)=\ww_Q(\E,\beta,d)$, and in (i) the integer
$M_Q(\E,\beta)$ is obtained from $\ww_Q(\E,\beta,d)$ by replacing $\Irr_d(Q)$ by $\Cl(Q)$. By
\cite[Lemma~7.5]{KLLS}, $M_Q(\E,\beta)=0$ unless $Q$ is $\E$-radical.

Let $\sigma=(P_0<\cdots<P_t)\in\mathcal{S}$. By definition each morphism $R\to S$ in
$N_\F(\sigma)$ extends to a morphism $P_tR\to P_tS$ in $\F$ that maps every $P_i$ onto itself.
This extension belongs to $N_\F(\sigma)$. Hence $P_t$ is normal in $N_\F(\sigma)$. By
\cite[Part~I, Proposition~4.5]{AKO}, every $N_\F(\sigma)$-centric-radical
subgroup contains $P_t$. Thus we may restrict the sum defining $M(N_\F(\sigma),\alpha(\sigma))$
to representatives $Q$ of the $N_\F(\sigma)$-conjugacy classes of $N_\F(\sigma)$-centric
subgroups that contain $P_t$.

Suppose that $P_t\le Q\le N_D(\sigma)$. If $Q$ is $N_\F(\sigma)$-centric, then $Q$ is
$\F$-centric by \cite[Proposition~4.6(1)]{KLLS}, since $P_tQ=Q$. The converse follows from
$N_\F(\sigma)\subseteq\F$. An $\F$-isomorphism between two such subgroups belongs to
$N_\F(\sigma)$ if and only if it maps each $P_i$ onto itself. Since every $P_i$ is normal in
$Q$, all inner automorphisms of $Q$ satisfy this condition. If $Q$ is $\F$-centric, then
\begin{equation}\label{eq:stabiliser}
 \Out_{N_\F(\sigma)}(Q)=\Out_\F(Q)_\sigma,
\end{equation}
where $\Out_\F(Q)_\sigma$ is the stabiliser of $\sigma$ in $\Out_\F(Q)$, and $\alpha(\sigma)_Q$ is
the restriction of $\alpha_Q$ to this group. Indeed, since $P_tQ=Q$, the
homomorphism $\Out_{N_\F(\sigma)}(Q)\to\Out_\F(P_tQ)$ in \cite[Proposition~4.6(3)]{KLLS} is the
inclusion.

Consider the pairs $(\rho,Q)$, where $Q$ is $\F$-centric and $\rho$ is a nonempty chain of
nontrivial normal subgroups of $Q$. An isomorphism from $(\rho,Q)$ to $(\rho',R)$ is an
$\F$-isomorphism $Q\to R$ mapping $\rho$ to $\rho'$. Denote by $M_Q(\rho)$ the sum defining
$M_Q(\F,\alpha)$ with $\Out_\F(Q)$ replaced by $\Out_\F(Q)_\rho$ and $\alpha_Q$ restricted to
this subgroup. Thus the chains in this sum are the normal chains of $p$-subgroups of
$\Out_\F(Q)_\rho$ starting at~$1$. An isomorphism from $(\rho,Q)$ to $(\rho',R)$
induces an isomorphism
$\Out_\F(Q)_\rho\to\Out_\F(R)_{\rho'}$ and maps $\Irr_d(Q)$ onto $\Irr_d(R)$ and $\Cl(Q)$ onto
$\Cl(R)$. The restrictions of $\alpha_Q$ and $\alpha_R$ correspond to each other under this
isomorphism of stabilisers by \cite[Definition~4.1]{KLLS}. Hence $M_Q(\rho)=M_R(\rho')$. We
claim that
\begin{equation}\label{eq:pairs}
 \sum_{\sigma\in\mathcal{S}}(-1)^{|\sigma|}M(N_\F(\sigma),\alpha(\sigma))
   =\sum_{(\rho,Q)}(-1)^{|\rho|}M_Q(\rho),
\end{equation}
where the sum on the right is over a set of representatives of the
isomorphism classes of pairs.

Let $(\rho,Q)$ be one of these pairs, and let $\sigma=(P_0<\cdots<P_t)$ be the chain in
$\mathcal{S}$ that is isomorphic in $\F$ to $\rho$. By \cite[Proposition~5.8]{Lin}, there is an
isomorphism from $\rho$ to $\sigma$ in $\F$ that extends to a morphism $N_D(\rho)\to D$ in $\F$.
Since $Q\le N_D(\rho)$, the restriction of this morphism to $Q$ is an isomorphism from
$(\rho,Q)$ to a pair $(\sigma,Q_1)$ with $P_t\le Q_1\le N_D(\sigma)$. For fixed $\sigma$ two
such pairs $(\sigma,Q_1)$ and $(\sigma,Q_2)$ are isomorphic if and only if $Q_1$ and $Q_2$ are
$N_\F(\sigma)$-conjugate. Moreover, we have
$M_{Q_1}(N_\F(\sigma),\alpha(\sigma))=M_{Q_1}(\sigma)$ by \eqref{eq:stabiliser}, since
$\alpha(\sigma)_{Q_1}$ is the restriction of $\alpha_{Q_1}$. This proves \eqref{eq:pairs}.

Fix a representative $Q$ of an $\F$-conjugacy class of $\F$-centric subgroups. Since $D\ne1$, we
have $Q\ne1$. Two pairs $(\rho,Q)$ and $(\rho',Q)$ are isomorphic if and only if $\rho$ and
$\rho'$ lie in the same orbit of $\Out_\F(Q)$. Let $(Q)$ be the chain whose only term is $Q$, and
suppose that $\rho\ne(Q)$. If $Q$ is the last term of $\rho$, then let $\eta(\rho)$ be the chain obtained from $\rho$ by deleting $Q$. Otherwise let
$\eta(\rho)$ be the chain obtained from $\rho$ by appending $Q$. Since all terms of $\rho$ are
normal in $Q$, this is Linckelmann's pairing \cite[Definition~5.5]{Lin} for the fusion system
$\F_Q(Q)$ on $Q$, whose morphisms are the homomorphisms given by conjugation with elements of
$Q$. The map $\eta$ is an $\Out_\F(Q)$-equivariant involution on the set of all chains
$\rho\ne(Q)$ for this $Q$. Therefore it induces an involution on the set of orbits of
$\Out_\F(Q)$ on these chains. The chains $\rho$ and $\eta(\rho)$ have the same stabiliser in
$\Out_\F(Q)$, and their lengths differ by~$1$. Hence the contributions of their orbits to the
right side of \eqref{eq:pairs} cancel. The chain $(Q)$ is fixed by $\Out_\F(Q)$ and contributes
$M_Q(\F,\alpha)$. The sum over $Q$ is $M(\F,\alpha)$, which completes the proof.
\end{proof}

\end{document}